\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{booktabs,xcolor,tikz,fancyhdr}
\definecolor{ink}{HTML}{16476B}
\definecolor{jade}{HTML}{087C73}
\definecolor{ochre}{HTML}{994B13}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\PaperTitle}{A Complexity Dichotomy for Tensor-Train Axis Ordering at Fixed Width}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\vspace{-18pt}\bfseries\fontsize{18.5}{22}\selectfont A Complexity Dichotomy for Tensor-Train\\Axis Ordering at Fixed Width}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{\small\textcolor{ink}{Preprint \enspace$\cdot$\enspace 27 December 2026}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tabbound}{\mathcal B}
\newcommand{\compl}{^{\mathrm c}}
\allowdisplaybreaks[1]
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Given a tensor train of arbitrary width, can we permute its axes so that the same tensor admits a train of width at most $b$? Over the rationals and fixed finite fields we prove a dichotomy. For $1\le b\le4$ a polynomial-time algorithm finds an order and writes an exact train with every bond of minimum positive dimension in that order, or reports failure. For each fixed $b\ge5$ the decision problem is NP-complete.

At width four we group axes into blocks using ranks of partially contracted tensors. When many blocks compete for deletion, commuting matrix actions let us rule out a path or select a block we can restore in \emph{any} successful shorter order. This keeps the number of subproblems polynomial. We perform the rank tests directly on trains.

Over any field with a coefficient code and reader, a restriction to deterministic zero-one trains of width $b+1$ is NP-complete for every fixed $b\ge5$. At $b=5$ the axes are binary. Our reduction from unary \textsc{3-Partition} has at most linear output length. Each train it produces has an optimal order common to all fields.
\end{abstract}
\section{Which order gives a small tensor train?}\label{sec:intro}
Let $T$ be a tensor over a field $K$ on a finite set $V$ of $d\ge1$ axes of positive dimensions $n_i$. Write $r(S)$ for its matrix rank with rows indexed by tuples on $S$ and columns by tuples on $S\compl=V\setminus S$. For a permutation $\pi$ let $P_j$ be its first $j$ axes. Define
\[
 w(T)=\min_{\pi}\ \max_{1\le j<d}r(P_j),\qquad \max\varnothing=0.
\]
Number the axes $1,\ldots,d$ in the supplied order. An open-boundary tensor train (TT) has positive bond dimensions $w_0,\ldots,w_d$ with $w_0=w_d=1$. Its cores explicitly list every $w_{i-1}\times w_i$ slice $G_i[x_i]$ and give $T(x_1,\ldots,x_d)=G_1[x_1]\cdots G_d[x_d]$.
The width of this train is $\max_i w_i$. For $b\ge1$ an order admits an exact train of width at most $b$ precisely when all its nontrivial prefix ranks are at most $b$ (Proposition~\ref{prop:verify}). We call such an order successful. Only whole axes may be permuted.

For binary axes each of the $d-1$ cut matrices has $2^d$ entries. We can test a fixed rank bound directly on the cores. The challenge is choosing the order.

\begin{theorem}[Fixed-width dichotomy]\label{thm:gap}
Fix $b\ge1$ and let $K$ be $\mathbb Q$ or a fixed finite field. For explicit trains of arbitrary width over $K$, consider the decision problem $w(T)\le b$.
\begin{itemize}
\item For $1\le b\le4$ the problem is in P. In deterministic polynomial time we can also find a successful order and write an exact train with every bond of minimum positive dimension in that order, or report failure.
\item For $b\ge5$ the problem is NP-complete.
\end{itemize}
\end{theorem}

We measure time on multitape Turing machines in the input bit length. We use the rational code of Section~\ref{sec:encoding} and allow any coefficient code with a reader over a fixed finite field. The \emph{general language} consists of the strings encoding trains with $w(T)\le b$.\par
\pagebreak[3]
At $b=5$ consider a train with binary axes and six states at each internal bond. If the cut after axis~$14$ needs all six, can reordering make five states suffice at every cut?

\begin{theorem}[Saving one state]\label{thm:restricted}
Fix $b\ge5$ and a field $K$ with a coefficient code and reader. The general language is NP-hard. The \emph{restricted language} obtained by imposing the following conditions on the supplied train is NP-complete.

The train has $d>14$ axes of dimension $b-3$. Every internal bond has dimension $b+1$, and the cut after axis $14$ has rank $b+1$. Each slice is deterministic, meaning zero-one with at most one $1$ per row. The reordered train may use arbitrary cores over $K$.

One polynomial-time many-one reduction from unary \textup{\textsc{3-Partition}} serves both languages. The output always meets the input restrictions and has at most linear length. Only the words for zero and one depend on the field and code. For each source string the resulting train has an optimal order common to all fields. Any packing gives such an order of width $b$. If no packing exists, the supplied order is optimal with width $b+1$.
\end{theorem}

\paragraph{Given an order.}\label{par:given}
For the fields and codes of Theorem~\ref{thm:gap} and every fixed $b\ge1$, we can test a proposed order in deterministic polynomial time and on success write a train with bonds $\max(1,r(P_t))$ at all cuts $t$. The permutation alone certifies membership in NP. Section~\ref{sec:emit} gives the output formats and failure cases.

\paragraph{Why does the search stop branching?}
If a common contraction forces every rank in an interval to be at least $b-1$, only two levels remain up to width $b$. Greedy search then suffices, handling width two directly and width three after trying endpoint pairs in each component. At width four a third level can intervene.

In one component we search backwards from a target set of axes. Rank constraints group axes into blocks. With at least $177$ selected maximal blocks we can reject the target or choose one deletion. A branching target thus needs at most $176$ representatives and three more axes per side to witness its rank. This gives $182=176+2\cdot3$ slots, or $180=176+2\cdot2$ in saved intervals. Section~\ref{sec:overview} explains the threshold and the factor $72$ below.

\begin{theorem}[Search tables through width four]\label{thm:main}
Let $1\le b\le4$. For every $T$ over any field $K$ there exist search tables as in Section~\ref{sec:count}. Apply the padding of Lemma~\ref{lem:pad} with $4-b$ labels and work over $K(t)$. For $d$ axes the tables across all components together have at most
\[
 R(d)=\tabbound_{182}(d)+\max(0,4d-6)\tabbound_{180}(d)
 \quad\text{rows},\qquad
 \tabbound_e(d)=1+d\big(1+d(d+1)^e\big).
\]
Each row checks at most $72d(d+1)+1$ words of length at most $3d$. Once the rules are fixed, evaluating all these tables takes at most
\[
 R(d)\big(72d(d+1)+1\big)(3d+1)
\]
queries of cut ranks capped at five on the padded tensor over $K$.

For every admissible choice of tables, the search reports failure exactly when $w(T)>b$. Otherwise it gives an order realizing $T$ by a train over $K$ of width at most $b$. If the padded tensor is zero, any order works without tables.
\end{theorem}

\paragraph{What the tables count.}
Each row seeks a path of rank at most four between two cuts. We count saved intervals and failures. The query bound excludes rule selection and its auxiliary tests. Section~\ref{sec:work} counts field operations and zero tests. Section~\ref{sec:general} proves the bit bounds of Theorem~\ref{thm:gap}.

At fixed $b\ge1$, Proposition~\ref{prop:short} minimizes all bonds in any successful order with polynomially many field operations and zero tests over any field. With the codes there, the output length is at most quadratic in the input bit length over $\mathbb Q$ and linear over a fixed finite field.

\paragraph{Plan of the proofs.}
Section~\ref{sec:oracle} finds rank witnesses by sweeping the supplied train. Section~\ref{sec:paths} gives the two-level search and the algorithms through width three. For width four, Sections~\ref{sec:product}--\ref{sec:repair} show how to delete a block and repair \emph{any} shorter solution. This lets the tables save only one successful order per row. Section~\ref{sec:count} bounds the number of rows and proves Theorem~\ref{thm:main}.

Section~\ref{sec:hard} proves Theorem~\ref{thm:restricted} using only Section~\ref{sec:oracle} and the bit format of Section~\ref{sec:encoding}. The rank bound forces items to occupy disjoint intervals of a clock. Six states suffice to write the binary train. A finite-state test whose acceptance table may depend on the field verifies cuts of deterministic inputs of the specified shape.

Section~\ref{sec:general} completes the proof of Theorem~\ref{thm:gap}, including rule selection at width four. The machine can revisit rows and try extra words. Given a successful order, it computes each core independently using Section~\ref{sec:recovery}.

\paragraph{Order recovery and optimization.}
Chen, Lu and Zhang \cite[Assumption~4.7, Theorem~4.8 and Corollary~4.9 in the preprint]{clz} recover an underlying TT order up to reversal from exact entry queries under dimension conditions, with a measure-zero exceptional set of real core parameters. Tichavsk\'y and Straka \cite[Section~V, Algorithm~4]{ts} use a greedy TT-cross method that can query entries of a supplied TT. Their method gives no guarantee of optimality.

For the supplied order, Vilmart \cite[Theorem~19 and Corollary~20]{vilmart} minimizes the TT ranks over arbitrary fields by two sweeps, allowing internal rank zero for the zero tensor. We require positive bonds, allow the proposed order to differ from the supplied one and account for bit costs even over $\mathbb Q$.

\paragraph{Relation to algebraic branching programs.}
Giving slice $j$ of core $i$ weight $x_i^j$, starting at $j=0$, identifies $T$ with the coefficient array of a polynomial computed by a read-once oblivious algebraic branching program. Binary axes give multilinear polynomials. Nisan's rank characterization for noncommutative branching programs \cite[Theorem~1]{nisan} has a fixed-order counterpart here. For a nonzero polynomial, the minimum number of vertices in each internal layer is the rank of its prefix coefficient matrix \cite[Theorem~3.6]{bdgt}, precisely $r(P_j)$ at layer $j$. For the two directions see Gurjar et al.\ \cite[Lemmas~2.2 and~2.5 and footnote~2]{gkst}.

Bhargava, Dutta, Ghosh and Tengse \cite[Theorems~4.2, 4.5 and 6.6]{bdgt} study hardness with the target width as input and randomized search for generic inputs. For dense input of constant degree they also note NP-completeness with the width given as part of the instance \cite[immediately before Corollary~1.5]{bdgt}. Ramya and Shastri \cite[Theorem~25]{rs} establish hardness of the variable-width decision problem even for quadratic forms. Their approximation result \cite[Theorem~16]{rs} uses circuit input. In our reduction both the target and supplied widths are fixed independently of the packing instance. For NP membership only the target needs to be fixed over the rationals and finite fields.

Kaplan, Shpilka and Tal \cite[Section~5.3.1, Theorem~5.16]{kst} reconstruct the layers separately from nonadaptive evaluations. They assume a representation of bounded width in the given order, a hitting set for that class, and characteristic zero or greater than the individual degree. Our input is an explicit train in a possibly different order. We test the proposed order without a promise of success, finding minors directly in the coefficient array even in small characteristic.

Bhargava et al.\ \cite[Section~5, Algorithm~2]{bdgt} search the graph of low-rank subsets by adding one variable per edge. Our tables visit only the subsets reached by the deletion rules.

\paragraph{Deterministic inputs.}
Bollig \cite[Definition~6 and Theorem~1 in the preprint]{bollig} proves NP-completeness of deciding whether a complete ordered binary decision diagram has an equivalent complete diagram of width at most $W$ in some order. There $W$ is an input. In Theorem~\ref{thm:restricted} the target is fixed and the reordered train may use arbitrary cores over $K$.

\section{Rank witnesses on a supplied train}\label{sec:oracle}
For disjoint $L,R\subseteq V$, let $M_{L,R}(z)$ be the $L$-by-$R$ matrix obtained by contracting every other axis $i$ against a covector $z_i$. For an extension $F$ of $K$, write $h_F(L,R)$ for the maximum rank of this matrix over choices with coordinates in $F$. Fix an infinite extension, for instance the rational function field $K(t)$, and write $h$ for the maximum over this field. Enlarging either group cannot decrease $h$, since contraction on a row or column axis cannot increase rank. Thus
\[
 h(L,R)\le h(S,S\compl)=r(S)\qquad (L\subseteq S\subseteq R\compl).
\]
For $T\ne0$ we have $h(\varnothing,\varnothing)=1$.

\paragraph{How many scalars suffice?}
Fix $j\ge1$ and a finite set $\Sigma\subseteq F$ of more than $j$ scalars. Suppose some $j\times j$ minor is nonzero over an extension of $F$. Vary one scalar coordinate. The matrix is affine in that coordinate, so the minor has degree at most $j$. One of the values in $\Sigma$ keeps it nonzero. Repeat with the previous choices fixed. Thus the threshold test $h_F(L,R)\ge j$ is unchanged by further extension, and a witness can use only coordinates in $\Sigma$. In particular, for $F\subseteq F'$ we have
\[
 \min(h_F(L,R),b+1)=\min(h_{F'}(L,R),b+1)\qquad (|F|\ge b+2).
\]
Six distinct scalars suffice for the capped tests at width four. For ordinary cut ranks every field extension preserves the full rank, by minors.

\begin{lemma}[Sparse sums]\label{lem:sparse}
Over any commutative ring, if a finite sum of $j\times j$ matrices has nonzero determinant, some subsum of at most $j$ matrices has nonzero determinant.
\end{lemma}
\begin{proof}
Index the matrices by $i\in I$. Expand by multilinearity in the rows and group the terms by the exact set $U$ of indices used, with sum $c_U$ in each group. Then
\[
 \det\Big(\sum_{i\in Y} A_i\Big)=\sum_{U\subseteq Y}c_U
 \qquad(Y\subseteq I),\qquad c_U=0\quad (|U|>j).
\]
Choose a smallest $U$ with $c_U\ne0$. The determinant for $Y=U$ equals $c_U$.
\end{proof}

\begin{lemma}[Compressed rank tests]\label{lem:oracle}
Let $T$ be supplied as a train of width $W$, put $D=\max_i n_i$, and take $\Sigma\subseteq F$ as above. The following sweep over $F$ tests $h_{F'}(L,R)\ge j$ for any extension $F'$ of $F$. It tries at most
\[
 d(D|\Sigma|+1)^j\,j!\,W^j
\]
rows before basis selection, counting repetitions. Each retained row with nonzero final readout gives a nonsingular minor on $j$ coordinate rows and $j$ coordinate columns at one common outside evaluation over $F$, with at most $j$ nonzero coordinates per outside axis.
\end{lemma}
\begin{proof}
If the threshold holds, take a witnessing minor evaluated over $\Sigma$. With all but one outside covector fixed, its matrix is a sum $\sum_v z_i(v)A_v$. Lemma~\ref{lem:sparse} lets us set all but at most $j$ coordinates to zero while preserving nonvanishing. Repeat for each outside axis, keeping the same row and column indices.

It remains to find such a witness without listing all minors. At layer $i$ choose a table of covectors $u_i(a,b)$ for $1\le a,b\le j$. On $L$ choose a physical coordinate for each row $a$ and use the corresponding coordinate covector for every $b$. On $R$ do the same for each column $b$. Elsewhere use a single covector throughout the table. Form it by adding the contributions of $j$ slots, each blank or specifying a physical coordinate and a scalar in $\Sigma$ to add there. This menu of at most $(n_i|\Sigma|+1)^j$ tables per layer includes all the required choices. Every choice gives a valid evaluation, even if coordinates repeat.

Write $H_i^{ab}=\sum_v u_i(a,b)(v)G_i[v]$. The entry at $(a,b)$ is the product of the $H_i^{ab}$ in train order. Sweep from right to left. At a bond of dimension $p$ a row has $j!p^j$ entries, one block for each permutation $\sigma$ of $1,\ldots,j$. Start with an all-ones row at the right boundary. For each table multiply block $\sigma$ on the right by
\[
 \left(\bigotimes_{b=1}^j H_i^{\sigma(b),b}\right)^{\!\top}.
\]
At the left boundary the blocks are scalars, and their signed sum is the determinant.

At each layer extend every retained row by every table. Keep a maximal independent subset of the resulting rows, recording the actual suffix choices that produced each one. The map for each table is linear, so the retained rows span the rows from all suffix choices. The final signed sum is a linear functional. It is nonzero on some retained row exactly when a witness exists. The labels of each such row specify the promised pivot. Each outside covector still has support of size at most $j$ because it came from $j$ slots. Repeated slots may add to a value outside $\Sigma$.

At most $j!W^j$ rows survive at each bond. Multiplying by the menu size and summing over the $d$ layers proves the stated bound.
\end{proof}

\paragraph{Relation to identity testing.}
Raz and Shpilka \cite[Theorem~4]{razshpilka} compress a level of a noncommutative branching program using a basis. Gurjar, Korwar, Saxena and Thierauf \cite[Lemmas~2.2 and 2.5, Definition~2.4 and Section~3.1]{gkst} describe coefficient spaces of read-once oblivious programs and extend spanning sets one layer at a time. Bhargava et al.\ \cite[Lemma~3.12]{bdgt} use a determinant of random evaluations to test the coefficient rank for a bipartition. In Lemma~\ref{lem:oracle}, sparse evaluations give finite menus. Keeping the choices attached to each row recovers actual coordinate indices together with the evaluation shared by all entries of the minor.

\begin{proposition}[Verification and reconstruction]\label{prop:verify}
For any field and $b\ge1$, a permutation admits a train of width at most $b$ exactly when every nontrivial prefix has rank at most $b$. For $T\ne0$ a single train realizes all prefix ranks simultaneously, including the two boundary ranks.
\end{proposition}
\begin{proof}
A bond of dimension $p$ factors its cut matrix through $K^p$. For the converse we give the row basis construction over $K$ (compare \cite[Theorem~2.1]{oseledets}). If $T=0$, take all slices to be zero of size one. Otherwise choose a basis from the actual rows at every prefix. At the empty prefix take the unique row $T$.

When the next axis is $i$, restrict each current basis row to $x_i=v$. This is a row of the next matrix. Its coefficients in the next basis give one row of the core slice indexed by $v$. Iterating these expansions expresses every tensor entry as a product of slices followed by the last basis value. Absorb this nonzero scalar into the last core. Every basis has cardinality equal to the corresponding rank, so all these dimensions are attained in the same order.
\end{proof}

\begin{lemma}[Padding]\label{lem:pad}
Add $t$ fresh labels to each axis. Keep $T$ on all-old tuples and put one on each tuple consisting entirely of one fresh label. Put zero elsewhere. Every nontrivial cut rank increases by exactly $t$. A supplied train extends with $t$ additional states at each internal bond. A deterministic zero-one train remains deterministic and zero-one.
\end{lemma}
\begin{proof}
After zero rows and columns are suppressed the cut matrix is a direct sum with $I_t$. Give each fresh label its own train path with weight one only on that label, sharing the original boundary states. For a single axis add the new scalar slices directly. On an old label only old transitions remain. A fresh label allows only the transition on its own path. This preserves the row condition, so each tuple has at most one accepting path.
\end{proof}
Thus the same order meets a bound $b$ before padding exactly when it meets $b+t$ afterwards. We will use $t=4-b$ for small thresholds and $t=b-5$ to transfer the packing construction to larger thresholds.

\section{Rank witnesses and paths of cuts}\label{sec:paths}
Work with a nonzero tensor over an infinite field. For Theorem~\ref{thm:main} this is the padded tensor over $K(t)$, unless it is zero. The \emph{support on $S$} is the column space of the flattening with $S$ on the row side. Its dimension is $r(S)$.

Call a cut good if its rank is at most four. An interval $(J,H)$ with disjoint boundaries has initial left set $J$ and final left set $G=H\compl$. A path to $S$, where $J\subseteq S\subseteq G$, starts at $J$ and adds one axis at a time until it reaches $S$. Every cut on the path, including both endpoints, must be good. The full interval has $J=H=\varnothing$. We write $S+i$ for $S\cup\{i\}$.

Working backwards from $S$, one could try every $i\in S\setminus J$ as the last axis. This leaves a potential row for every subset between $J$ and $G$. We will limit how often several choices are needed. A small rank witness describes the targets where we branch. When this description would need too many blocks, Sections~\ref{sec:product}--\ref{sec:repair} give a rule with at most one smaller target.

\begin{lemma}[Local detection]\label{lem:local}
Suppose $L\subseteq A$, $R\subseteq B$ and $A\cap B=\varnothing$. If $h(A,B)>h(L,R)$, adding at most one axis from $A\setminus L$ on the left and at most one from $B\setminus R$ on the right already increases the rank.
\end{lemma}
\begin{proof}
Work over an infinite extension. Put $k=h(L,R)$ and suppose that every such small enlargement has rank at most $k$. Choose product evaluations $z,w$ attaining $h(L,R),h(A,B)$, respectively. For each pair of coordinate tuples $x$ on $A$ and $y$ on $B$, replace $w_i$ on $A$ and $B$ by the coordinate covectors selecting $x_i$ and $y_i$, respectively. Denote the resulting family by $w^{xy}$. With a single scalar parameter $t$, set
\[
 F_t(x,y)=M_{L,R}\bigl((1-t)z+t w^{xy}\bigr),\qquad
 M_t(x,y)=F_t(x,y)_{x|_L,\,y|_R}.
\]
The interpolation acts separately on each covector, including those outside $A\cup B$. At $t=0$ all blocks $F_0(x,y)$ have a common invertible pivot of size $k$, with row and column lists $a,b$. At $t=1$ the matrix $M_1$ equals $M_{A,B}(w)$. Multiply the pivot determinants for all blocks by a minor of $M_t$ attaining the rank of $M_1$ at $t=1$. Each factor is a nonzero polynomial in $t$. Choose a value where the product is nonzero. Then $\rk M_t\ge h(A,B)$ and every $W(x,y)=F_t(x,y)_{a,b}$ is invertible.

Write $F=F_t$. Call $x,x'$ adjacent if they differ on at most one axis of $A\setminus L$, allowing arbitrary changes on $L$. Define adjacency for $y,y'$ likewise. For adjacent pairs, the four blocks
\[
 \begin{pmatrix} F(x,y)&F(x,y')\\ F(x',y)&F(x',y') \end{pmatrix}
\]
together have rank at most $k$. Indeed, leave the changed axes outside $L,R$ open on their respective sides. All other contracted covectors agree, so each block comes from the same small enlargement by a left map depending only on the row tuple and a right map depending only on the column tuple. Eliminating the pivot in the first block gives
\[
 F(x',y')=F(x',y)_{:,b}\,W(x,y)^{-1}\,F(x,y')_{a,:}.
\]
For adjacent $x,x'$, taking columns $b$ on both sides shows that
\[
 F(x',y)_{:,b}W(x,y)^{-1}
   = F(x',y')_{:,b}W(x,y')^{-1}.
\]
Thus the left multiplier stays fixed along a path of single-coordinate changes from $y$ to any $y'$. This extends the elimination identity to all pairs $y,y'$. Now taking rows $a$ shows that $W(x,y)^{-1}F(x,y')_{a,:}$ stays fixed along any path in $x$. Both grids are connected, and a point is adjacent to itself. Fixing $x,y$ and selecting row $x'|_L$ and column $y'|_R$ now factors $M_t$ through dimension $k$. Hence $h(A,B)\le k$.
\end{proof}

The following graph has a precedent in polynomial factorization. Shpilka and Volkovich \cite[Section~4 of the author version]{sv} use a determinant involving two variable substitutions to find factors in disjoint variables. They test the edges using a hitting set. Here the vertices are axes, and we use the same contraction for all entries of a minor. Lemma~\ref{lem:oracle} tests its existence directly on a train, also at higher rank thresholds.

\begin{lemma}[Components]\label{lem:components}
The graph joining distinct $i,j$ when $h(\{i\},\{j\})\ge2$ is a disjoint union of cliques. Its components give independent tensor factors.
\end{lemma}
\begin{proof}
Suppose $i,j$ are distinct and not joined. Leave a third axis $\ell$ open with them and contract all other axes over an infinite extension so as to attain both $h(\{i\},\{j,\ell\})$ and $h(\{j\},\{i,\ell\})$. This is possible by taking the product of two nonzero minor polynomials. Varying the covector on $\ell$ gives a space of matrices of rank at most one. Fix a nonzero $uv^\top$ in this space. Every other rank-one matrix must share its column or row line, since otherwise their sum has rank two. If one matrix shared only the column line and another only the row line, their sum would have rank two. A common column line gives $h(\{i\},\{j,\ell\})=1$, and a common row line gives the corresponding equality for $j$. Thus $i,j$ have no common neighbor, proving the clique assertion.

Across a component $C$ and its complement, Lemma~\ref{lem:local} applied from empty groups gives $r(C)=1$. Indeed, each two-axis test across the partition has rank one, as does each one-sided test. At any entry $T(a)\ne0$ the rank-one identity splits off $C$. Repeating for all components and taking ranks of Kronecker products gives
\[
 T(x)=T(a)\prod_C\frac{T(x_C,a_{C\compl})}{T(a)},\qquad
 r(P)=\prod_C r(P\cap C).
\]
\end{proof}

For a supplied train, Lemma~\ref{lem:oracle} with $j=1$, $L=V$ and $R=\varnothing$ gives a nonzero entry $a$. The graph uses only $j=2$, so three distinct evaluation scalars suffice for its edges. For each component use the tensor $T_C(x_C)=T(x_C,a_{C\compl})$ on the axes of $C$ alone. The product formula gives $r_{T_C}(P)=r_T(P)$ for $P\subseteq C$. For any positive width bound, filtering a successful order to each component gives successful orders there. Conversely, successful component orders concatenate in any order.

Each $T_C$ has a single component. Otherwise a rank-one cut separating two of its axes would lift to a rank-one cut of $T$, contradicting their edge in the original graph. In a single component, $h(L,R)\ge2$ for nonempty disjoint $L,R$ by the clique property and monotonicity.

\begin{lemma}[Projection]\label{lem:proj}
For $Y\subseteq X$, if $h(Y,X\compl)=r(Y)$, then $r(P\cap Y)\le r(P)$ for every $P\subseteq X$.
\end{lemma}
\begin{proof}
Contract $X\setminus Y$ at a product evaluation attaining $h(Y,X\compl)$. The support on $Y$ can only shrink and has unchanged dimension. The support on any subset of $Y$ is obtained by taking the span of all further contractions of this same space. Thus the rank on $P\cap Y$ is unchanged. The contraction acts on both sides of $P$, so the resulting rank is at most $r(P)$.
\end{proof}

Let $S$ be a good target and $i\in S\setminus J$. If $Y=S\setminus\{i\}$ is good and $h(Y,S\compl)=r(Y)$, then $S$ and $Y$ have equivalent reachability from $J$. Delete $i$ from a path in one direction and append it in the other.

\paragraph{Implications.}\label{par:imp}
Fix $J\subseteq S\subseteq H\compl$ with $r(S)=k\le4$. Starting from $J,H$, apply Lemma~\ref{lem:local} toward $S,S\compl$ until we obtain a \emph{witness}
\[
 J\subseteq L\subseteq S,\qquad H\subseteq R\subseteq S\compl,\qquad h(L,R)=k .
\]
Each gain adds at most one axis per side, so at most $k-h(J,H)$ axes are added per side. This is at most three, and at most two in a single component with both boundaries nonempty.

Keep this witness fixed. Set $B=V\setminus(L\cup R)$. For $i\in B$, force $i$ right if $h(L+i,R)>k$ and left if $h(L,R+i)>k$. On \emph{all} ordered pairs of distinct axes in $B$, including those already forced, draw the arrows
\[
 i\longrightarrow j\quad\text{if}\quad h(L+i,R+j)>k .
\]
An arrow requires $j$ on the left whenever $i$ is on the left. Among cuts between $L$ and $R\compl$, these rules characterize rank $k$ by monotonicity and Lemma~\ref{lem:local}.

Propagate forced left choices along arrows and forced right choices against arrows until stable. Restrict to the free axes and collapse strongly connected components into blocks. Among blocks placed left, call one maximal if no other selected block requires it. The forced left axes and the closure of the selected maximal blocks recover the selection in $B$. Removing any subcollection of these maximal blocks from $S$ preserves all implications. The resulting set $Y$ satisfies
\[
 k=h(L,R)\le h(Y,S\compl)\le r(Y)=k.
\]
Thus Lemma~\ref{lem:proj} projects any path to $S$ onto one to $Y$. For a single deleted axis, appending it reverses the reduction. If no such single-axis projection applies, every selected maximal block has at least two axes.

\subsection{Searching between two rank levels}
The next lemma applies over any field and also covers auxiliary tensors with several components. A single product evaluation suffices.

\begin{lemma}[Crossing]\label{lem:high}
For cuts $X,Y$, put $B=X\cap Y$, $A=X\setminus Y$, $C=Y\setminus X$, $D=(X\cup Y)\compl$ and write
\[
 p=r(X),\qquad q=r(Y),\qquad b'=r(B),\qquad e=r(X\cup Y).
\]
Let $k\ge0$ be an integer. Suppose some product covectors $\alpha,\gamma$ on $A,C$ give a $B$-by-$D$ matrix $\alpha\gamma T$ of rank at least $k$, possibly over an extension field.
\begin{enumerate}
\item If $p\le k$, then $e\le q$, with equality only if $b'=k$. There is no upper bound on $q$ in this hypothesis.
\item If $p,q\le k+1$ and $b'>k$, then $e\le k+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Work over the field of the evaluation. Write $U,W$ for the supports on $AB,BC$, identifying groups of axes with their coordinate spaces. The images $\alpha(U),\gamma(W)$ in $B$ have dimension at least $k$ since each contains the $B$ support of $\alpha\gamma T$. If $p\le k$, then $\alpha$ is injective on $U$. Thus $\alpha T$ retains the full $D$ support of dimension $e$. Its opposite support on $BC$ lies in $W$, giving $e\le q$. Equality forces that support to be $W$, so $W\subseteq\alpha(U)\otimes C$. The original $B$ support then has dimension at most $k$, and the common evaluation gives $b'\ge k$.

For the second assertion suppose $e\ge k+2$. Neither contraction on $U,W$ can be injective, since either would preserve the $D$ support and give $e\le k+1$. Hence $p=q=k+1$ and both images have dimension $k$. The $BC$ support of $\alpha T$ lies in $W\cap(\alpha(U)\otimes C)$, a proper subspace of $W$ since $b'>k$. Its dimension is at most $k$. The symmetric statement holds for $\gamma T$. Both $D$ supports contain the $D$ support $D_0$ of $\alpha\gamma T$, so all three coincide and have dimension $k$.

Quotient $D$ by $D_0$. The new tensor has last support dimension $e-k\ge2$, yet its $AB$ and $BC$ supports lie in the respective one-dimensional kernels. Splitting off the rank-one $AB$ cut writes it as $u_{AB}\otimes v_{C,D/D_0}$. Its $BC$ rank is the product of the $B$ rank of $u$ and the last rank of $v$, at least two, a contradiction.
\end{proof}

\begin{proposition}[High intervals]\label{prop:high}
Let $1\le b\le4$, $G=H\compl$, $m=|G\setminus J|$ and $h(J,H)\ge b-1$. A deterministic search returns a path from $J$ to $G$ with all ranks at most $b$, or reports that none exists, using at most $m^4+1$ queries of the form $\min(r(P),5)$.
\end{proposition}
\begin{proof}
Every cut in the interval has rank at least $b-1$. For any two such cuts $X,Y$ we have $h(X\cap Y,(X\cup Y)\compl)\ge b-1$ by monotonicity. Apply Lemma~\ref{lem:high} with $k=b-1$. To use the same levels for every $b$, put
\[
 r'(P)=r(P)+(4-b).
\]
This shifts the numbers we test, including at the endpoints. It does not change the tensor. The lower level becomes three, and the allowed upper level becomes four. In the rest of the proof use these shifted ranks, capped at five when queried. Both assertions of Lemma~\ref{lem:high} now hold with threshold three, since the shift preserves all comparisons.

Suppose a continuation from $P$ to $G$ exists. For any $P\subseteq X\subseteq G$ of rank three, take the union of $X$ with every cut of this continuation. The first assertion keeps each union good, so deleting repetitions gives a continuation from $X$.

If $r'(P)=4$, any good step $P+z$ also preserves solvability. Add $z$ to successive cuts $Q$ of the old continuation. Inductively suppose $Q+z$ is good and the next cut is $Q+y$. Once $z$ occurs, the unions are the original cuts. Otherwise, if $r'(Q+z)=3$, the first assertion shows that its union with $Q+y$ is good. If $r'(Q+z)=4$, we must have $r'(Q)=4$. Indeed, if $r'(Q)=3$, the union of $Q$ and $P+z$ has rank four, forcing equality in the first assertion and rank three at their intersection $P$. Now $Q+z$ and $Q+y$ meet at $Q$, so the second assertion gives a good union.

Query $J$ and reject if it is bad. At the target return the path so far. Otherwise scan all available steps once, recording the good ones and their ranks. Try them in a fixed order with rank three first. After each trial's first step, take the first good step in successive scans while at rank four. Stop at rank three or the target and keep the segment. On reaching a dead end, discard the trial and try the next recorded step. Reject if all trials fail. Repeat from each retained endpoint. If a continuation exists, a trial starting with its first step can proceed by the rank-four argument. Any earlier successful trial also works, by the rank-three argument or because it reaches the target.

For $m\ge1$ each phase uses at most $m+m((m-1)m)\le m^3$ queries, since the initial scan supplies the first step of every trial. Each retained segment consumes at least one axis, so there are at most $m$ phases, even if the last one fails. The initial query at $J$ gives the stated total. For $m=0$ this query alone yields the empty path if $J$ is good and failure otherwise.
\end{proof}

\begin{corollary}[Orders at widths two and three]\label{cor:low}
For a nonzero tensor the width-two problem takes one high interval. For width three it suffices to solve one high interval per ordered pair of distinct axes in each component.
\end{corollary}
\begin{proof}
At width two take $J=H=\varnothing$. The lower bound follows from $h(\varnothing,\varnothing)=1$.

At width three use the components of the original tensor. Take a singleton as its own order. For a larger component $C$, try first axis $i$ and last axis $j$, with $i\ne j$. Use
\[
 J=\{i\},\qquad G=C\setminus\{j\},\qquad H=G\compl .
\]
The clique property of Lemma~\ref{lem:components} gives $h(J,H)\ge h(\{i\},\{j\})\ge2$. Thus Proposition~\ref{prop:high} applies with $b=3$. Even for $|C|=2$ it checks the initial cut, which is also the final one.

A successful middle word extends by putting $i$ first and $j$ last, since the two additional cuts $\varnothing,C$ have rank one. Conversely the first and last axes of any successful order of $C$ are tried, and its middle word is a path in their interval. Failure for every pair rules out a successful order of $C$. Concatenate the component orders by Lemma~\ref{lem:components}.
\end{proof}

\subsection{How to choose one deletion at width four}\label{sec:overview}
The endpoint argument gives a lower bound of two, leaving ranks two, three and four. Return to a good target $S$ in a single component. Suppose no single-axis projection applies. We can project a path to $S$ onto one to $S\setminus K_i$ for any selected maximal block $K_i$. But $K_i$ has at least two axes. Appending it one axis at a time introduces intermediate cuts whose ranks the projection does not control.

\paragraph{Why $177$ blocks suffice.}
Section~\ref{sec:product} represents each block by matrices of size $k=r(S)\le4$. Matrices from different blocks commute. At most $k^2-1\le15$ blocks are needed to generate the algebra of all the matrices, so the matrices within each remaining block commute as well. Starting with $177=15+162$ blocks leaves at least $162$ candidates. Their commutative algebra has dimension at most five. Lemma~\ref{lem:extract} extracts a family of $N_s$ blocks in an algebra of dimension $s$ such that products from \emph{any} $q_s$ of them span it. Take $N_2=15$, $q_2=1$ and, for $3\le s\le5$, put $q_s=N_{s-1}$ and $N_s=2q_s+6$. This gives $N_3=36$, $N_4=78$ and $N_5=162$.

\paragraph{Why a large algebra rules out a path.}
Suppose $s\ge4$ and follow all $N_s$ blocks along a proposed path to $S$, before any deletion. At most six blocks can be open (partly read) at a good cut. Thus when $q_s$ blocks have just finished, at least $q_s$ remain untouched. From this cut until the last cut with $q_s$ untouched, we can fix $q_s$ whole blocks on each side. Their products span the algebra on both sides. If $t>0$ other family blocks are open in this interval, Section~\ref{sec:module} gives a faithful action of dimension $n$ with
\[
 n+t\le4,\qquad\text{hence}\quad n\le3\quad\text{and}\quad s\le n
\]
by Lemma~\ref{lem:orbit}. This contradicts $s\ge4$. Yet if none opens, the $N_s-2q_s=6$ blocks outside the fixed groups cannot pass from right to left.

\paragraph{Why one shorter order suffices.}
For $s=2,3$ we test each block for an internal order in each possible faithful action of dimension at most three. For $s=2$ the possibilities are the regular action and its direct sum with a line carrying one of at most two characters. For $s=3$ we need only the regular action and its dual.

Section~\ref{sec:repair} chooses a block $K_*$ whose list of successful types includes the lists of at least seven other blocks for $s=2$ and all $35$ others for $s=3$. This choice precedes the shorter path. On \emph{any} path to $S\setminus K_*$ we can again fix groups on both sides, now tracking those other blocks. We seek a block for which the action at one open cut works for its entire induced order.

For $s=2$ the regular action, if it occurs, works throughout because it is a summand of every possible action. Otherwise the character stays fixed while the block is open. For $s=3$ a change of type can be essential (Example~\ref{ex:switch}). With the same family designated throughout, the type can change only once, from dual to regular. At least three blocks pass through in disjoint intervals of open cuts, so we can avoid the change.

Take this block out of the shorter path. At one gap reinsert it together with $K_*$ using stored orders of a common type. For each gap the tables try at most $\max(15\cdot3,36\cdot2)=72$ pairs of a block and a type. Section~\ref{sec:count} supplies the stored orders by two-level searches and by reusing smaller intervals. This closes the recursion.

\section{Products of maximal blocks}\label{sec:product}
A witness lets us move selected maximal blocks as whole units. To study cuts through their interiors, we first represent their actions on the same matrix space. Work over the infinite field of Section~\ref{sec:paths}.

Fix a good target $S$ with witness $L,R$. Write $K_1,\ldots,K_m$ for the selected maximal free blocks, $D=S\compl$ and $C=S\setminus\bigcup K_i$. Removing any subcollection preserves the witness, so with $k=r(S)$,
\begin{equation}\label{eq:cube}
r(C)=r(D)=h(C,D)=k,\qquad r\Big(C\cup\bigcup_{i\in I}K_i\Big)=k
\quad(I\subseteq [m]).
\end{equation}
Here $[m]=\{1,\ldots,m\}$.

\begin{lemma}[Product representation]\label{lem:product}
For product evaluations $z_i$ of block $K_i$ one has
\[
 T(c,z,d')=U(c)F_1(z_1)\cdots F_m(z_m)W(d'),\qquad F_i(z_i^0)=I_k.
\]
The outside rows and columns span their full $k$-dimensional spaces. The coefficient spaces $V_i$ of the $F_i$ contain the identity and commute elementwise across distinct blocks. In a single component with $m\ge2$, each $V_i$ has dimension at least two.
\end{lemma}
\begin{proof}
Write $A(z)=M_{C,D}(z)$. By \eqref{eq:cube} there is a nonsingular $k\times k$ coordinate pivot $P=A(z^0)_{a,b}$. For a supplied train this is exactly the witness of Lemma~\ref{lem:oracle}. Set
\[
 U=A(z^0)_{:,b}P^{-1},\qquad W=A(z^0)_{a,:},\qquad F(z)=A(z)_{a,b}P^{-1}.
\]
Since $r(C)=r(D)=k$, the columns of $U$ and rows of $W$ form bases for the joint column and row supports of the family $A(z)$. Restricting to $a,b$ gives $A(z)=UF(z)W$ and $F(z^0)=I_k$.

For any partition $I,I^c$ of the blocks, the corresponding rank-$k$ cut factors $F$ as $X(z_I)Y(z_{I^c})$ through dimension $k$. At the base point the factors are inverses. Hence $F=F(z_I,z_{I^c}^0)F(z_I^0,z_{I^c})$. Extract single factors in any order. Product covectors span, so commutation extends to the coefficient spaces. Finally, when $m\ge2$ each $K_i$ is nonempty and proper. In a single component this gives $2\le r(K_i)\le\dim V_i$ by the factorization through $V_i$.
\end{proof}

Call a block open at a cut if some but not all of its axes are on the left. For $Q\subseteq K_i$ consider the matrix of $F_i$ with the first matrix index and $Q$ on the left. Its rank equals $r(C\cup Q)$. Indeed, all other blocks act on the right, and specializing them to their base points leaves the full spans of $U,W$.

For nonempty proper $Q$ this rank exceeds $k$, since equality would split a strongly connected component while preserving the witness. Adjoin the base covector to the coordinate labels on each axis. This adds only linear combinations of rows and columns. In the resulting block matrix $M_{ab}$ the all-base labels give $M_{00}=I_k$. Some Schur residual
\begin{equation}\label{eq:residual}
 D_{ab}=M_{ab}-M_{a0}M_{0b}
\end{equation}
is nonzero. It stays nonzero under every faithful unital representation of an algebra containing the coefficients. An open block thus costs at least one rank above the dimension of that representation.

\begin{lemma}[Open blocks]\label{lem:six}
For any nonzero tensor and rank witness as above, with any number of components or selected blocks, let $t$ count the selected maximal blocks open at a cut $Y$. Then $t+2\le r(Y)+k$, even when $Y$ splits the outer axes. In particular, at most six blocks are open at any good cut.
\end{lemma}
\begin{proof}
For each open block choose a nonzero residual $D_i$ for its split by $Y$, and denote the two factors subtracted in \eqref{eq:residual} by $A_i,B_i$. Contract the other blocks at base points and the outer axes by product covectors giving a row $u$ and a column $v$. Over an infinite extension the scalars $uv$ and $uD_iv$ can be made simultaneously nonzero by full spans and the nonvanishing of a finite product of polynomials. On each side use the base evaluation and a single chosen change in one open block at a time. By commutation across distinct blocks the resulting matrix is
\[
 M=N+\operatorname{diag}(0,uD_1v,\ldots,uD_tv),\qquad
 N=\begin{pmatrix}u\\uA_1\\ \vdots\\uA_t\end{pmatrix}
 \begin{pmatrix}v&B_1v&\cdots&B_tv\end{pmatrix}.
\]
We have $\rk M\le r(Y)$ since all evaluations respect the two sides, and $\rk N\le k$. The column spaces of $M,N$ share a first column whose first entry is $uv\ne0$. Their sum also contains the $t$-dimensional column space of $M-N$, where every first entry is zero. Thus the sum has dimension at least $t+1$ and the intersection has dimension at least one. The dimension formula gives $t+2\le\rk M+\rk N\le r(Y)+k$. At a good cut both terms on the right are at most four.
\end{proof}

\subsection{A small algebra acting faithfully}
We need both a dimension bound for commuting matrices (the Schur--Jacobson bound, cf.~\cite{mir}) and a description of the actions that fit within our rank budget. We prove both directly over the field of the action.

\begin{lemma}\label{lem:orbit}
Let $\A$ be a commutative unital algebra over any field $K$, acting faithfully and unitally on an $n$-dimensional space $M$. For $n=1,2,3,4$ the respective upper bounds on $\dim\A$ are $1,2,3,5$.
Write $E$ for the regular module $\A$ and $E^*$ for its dual, with $(af)(b)=f(ab)$. For $\dim\A\ge2$ and $n\le3$ the following list is complete up to $\A$-module isomorphism.
\begin{enumerate}
\item If $\dim\A=2$, then $M\simeq E$ for $n=2$ and $M\simeq E\oplus K_\chi$ for $n=3$. Here $K_\chi$ is a line acted on through a character $\chi\colon\A\to K$ (a unital $K$-algebra map). There are at most two such characters. Distinct characters give nonisomorphic sums.
\item If $\dim\A=3$, then $n=3$ and $M\simeq E$ unless $\A=K1\oplus \mathcal{N}$ for a two-dimensional ideal $\mathcal{N}$ with $\mathcal{N}^2=0$. In that case the two distinct types are $E$ and $E^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose $x\in M$ maximizing $p=\dim\A x$. Put $U=\A x$ and $I=\{a\in\A:ax=0\}$. Commutativity gives $IU=0$. For $y\notin U$ we have $y\notin Iy$. Indeed, if $iy=y$ for some $i\in I$, then
\[
 i(x+y)=y,\qquad (1-i)(x+y)=x .
\]
Thus $\A(x+y)$ contains both $U$ and $y$, contradicting maximality. It follows that $Iy$ is a proper subspace of $\A y$, of dimension at most $p-1$. For a basis $y_1,\ldots,y_{n-p}$ of a complement to $U$, the map $i\mapsto(iy_j)_j$ embeds $I$ in $\bigoplus_j Iy_j$ by faithfulness. Rank-nullity for evaluation at $x$ gives
\[
 \dim\A=p+\dim I\le p+(p-1)(n-p).
\]
Maximizing over $1\le p\le n$ gives the stated bounds. If $\dim\A\ge2$, then $p\ge2$. When $p=\dim\A=n$, the map $a\mapsto ax$ identifies $E$ with $M$.

In the remaining cases $n=3$ and $p=2$. For any $w\in U\setminus Kx$, choose $f\in M^*$ with $f(x)=0$ and $f(w)=1$. The map
\[
 D_f\colon M\longrightarrow E^*,\qquad
 D_f(z)(b)=f(bz),\qquad D_f(az)(b)=D_f(z)(ab)
\]
is $\A$-linear and injective on $U$. Indeed, if $z\in U$ and $D_f(z)=0$, evaluating at $1$ gives $z\in Kx$ and evaluating at an $a$ with $ax=w$ then gives $z=0$.

Suppose $\dim\A=2$. Then $U\simeq E$ and $D_f$ maps $U$ onto $E^*$. Its kernel is an invariant line complementary to $U$. On a generator $y$ of this line write $ay=\chi(a)y$. The action laws make $\chi$ a character. Distinct characters are linearly independent in $\A^*$, so there are at most two. Indeed, in a shortest nontrivial relation $\sum_j c_j\chi_j=0$, choose $a$ with $\chi_1(a)\ne\chi_2(a)$. Evaluating at $ab$ and subtracting $\chi_1(a)$ times the relation at $b$ gives a shorter nontrivial relation.

The isomorphism type recovers $\chi$, since
\[
 \chi(a)=0\quad\Longleftrightarrow\quad
 \rk(a\mid M)=\rk(a\mid E).
\]
Indeed, the ranks detect the kernel, and $\chi(a)$ is the unique scalar $t$ with $a-t1$ in that kernel.

Now suppose $\dim\A=3$. Take $0\ne i\in I$. Its action is nonzero and kills $U$, so $\ker i=U$ and $iM$ is an invariant line $Kw$. If $w\notin U$, then $Iw\subsetneq\A w=Kw$ gives $iw=0$, a contradiction. Also $w\notin Kx$ since $\A x$ is a plane. Use this $w$ in the construction of $D_f$. If $D_f(z)=0$, then $f(iz)=0$ forces $iz=0$ as $iz\in Kw$. Thus $z\in U$ and $z=0$. By dimension $D_f$ identifies $M$ with $E^*$.

Let $\chi$ be the character on $Kw$ and $\mathcal{N}=\ker\chi$. Then $\A=K1\oplus \mathcal{N}$ and $\dim \mathcal{N}=2$. For $z\notin U$, the intersection $\A z\cap U$ is proper in $\A z$ and contains $iz\ne0$. Thus
\[
 \A z\cap U=K(iz)=Kw \qquad (z\notin U),
\]
since $\dim\A z\le2$.
For $a\in \mathcal{N}$, we have $i(az)=a(iz)=0$, so $az\in\A z\cap U=Kw$. Each vector of $U$ is a difference of two vectors outside $U$. Hence $\mathcal{N}M\subseteq Kw$ and $\mathcal{N}(Kw)=0$, giving $\mathcal{N}^2=0$ by faithfulness.

All listed models are faithful, since multiplication is faithful and transposition preserves nonzero operators. In the square-zero case every $g\in E^*$ is killed by some $0\ne a\in \mathcal{N}\cap\ker g$, as $ab\in Ka$ for all $b\in\A$. No nonzero element kills $1\in E$, so the two types are distinct.
\end{proof}

\begin{lemma}[Uniform spanning family]\label{lem:extract}
Let $m\ge177$ indexed subspaces $V_i$ of $k\times k$ matrices over any field, $k\le4$, contain the identity and have dimension at least two. Suppose elements of distinct spaces commute. There are $N_s$ indices whose spaces belong to a common commutative unital algebra $\A$ of dimension $s$. The product space of any $q_s$ of them is $\A$, where
\[
\begin{array}{c|rrrr}
s&2&3&4&5\\ \hline
N_s&15&36&78&162\\
q_s&1&15&36&78
\end{array}
\]
A product space means the linear span of products with one factor per index.
\end{lemma}
\begin{proof}
Starting with the scalar matrices, adjoin a space $V_i$ whenever the current algebra fails to contain it, recording $i$. Each step strictly increases the dimension. Thus the algebra $\mathcal B$ generated by all $V_i$ needs at most $k^2-1\le15$ indices. Every unrecorded $V_i$ commutes with the recorded spaces, hence with all of $\mathcal B$, including itself. Keep \emph{all} indices whose spaces commute internally. This retains at least $162$ indices. Together their spaces generate a commutative algebra $\mathcal C$ of dimension at most five by Lemma~\ref{lem:orbit}. Even the discarded spaces commute with $\mathcal C$.

Choose a unital subalgebra $\A\subseteq\mathcal C$ of least dimension $s\ge2$ containing at least $N_s$ retained spaces, counting repeated spaces at distinct indices separately. This is possible since at least $162$ indices remain. Take any $N_s$ such indices. Their spaces generate $\A$, since an algebra of smaller dimension $t$ containing them would contain $N_s\ge N_t$ spaces. As before, at most $s-1\le4$ of these indices suffice. Thus among $u$ retained indices a generating family can be chosen from at most $\sum_{j=0}^4\binom uj\le5(u+1)^4$ candidates.

For $s=2$ each chosen space is the whole algebra. Otherwise suppose the product space $P$ of some $q_s=N_{s-1}$ chosen spaces is proper in $\A$. It contains each factor since every factor contains $1$. If $P$ is a subalgebra it contradicts minimality. If not, the stabilizer $B=\{a\in\A:aP\subseteq P\}$ is a unital subalgebra properly contained in $P$, since $1\in P$. Its dimension is at most $s-2$. Starting from the identity line, the number of strict growth steps in forming $P$ is \emph{at most} $\dim P-1\le s-2$. A factor causing no growth stabilizes the current product and, by commutativity, every later product. It thus lies in $B$. For $s=3,4,5$ this puts at least $14,34,75$ factors in dimensions at most $1,2,3$, respectively. The first is impossible and the others contradict minimality.
\end{proof}

\section{The action at a cut}\label{sec:module}
From now through Section~\ref{sec:repair}, take a target in a single component with at least $177$ selected maximal blocks. Lemma~\ref{lem:product} supplies the hypotheses of Lemma~\ref{lem:extract}. All axes, including those of blocks excluded during extraction, remain in the tensor.
Let $\mathcal F$ index the $N_s$ blocks of Lemma~\ref{lem:extract}. At a cut $Q$, freeze disjoint groups $\mathcal F_L,\mathcal F_R\subseteq\mathcal F$ of $q_s$ blocks each, wholly on the left and right, respectively. Designate a set $\mathcal D$ of indices with
\[
 \mathcal F_L\cup\mathcal F_R\subseteq\mathcal D\subseteq\mathcal F .
\]
All axes outside the designated blocks keep their positions at the cut. In particular, other blocks can be open and the outer axes can be split.

Set all designated blocks to their base points and insert $a\in\A$ in the product. Write the resulting entries as $\lambda_{xy}(a)$, with $x,y$ the remaining row and column labels. These linear forms separate the elements of $\A$. Indeed, setting all remaining blocks to their base points recovers $U(c)aW(d')$ for every $c,d'$, and both outer spans are full. Restore the frozen groups. Their coordinate products $p(\ell),q(r')$ span $\A$ on each side by Lemma~\ref{lem:extract}. The resulting matrix is
\[
 M(a)_{(\ell,x),(r',y)}=\lambda_{xy}\big(p(\ell)\,a\,q(r')\big).
\]
Put $n=\rk M(1)$. Call the blocks in $\mathcal D$ outside the frozen groups eligible.

\begin{lemma}[Module at a cut]\label{lem:module}
There is a faithful representation $\rho$ of $\A$ of size $n$ such that $M(a)=P\rho(a)H$ for all $a$, with $P$ of full column rank and $H$ of full row rank. The action depends only on the forms $\lambda_{xy}$. Restoring an eligible block whole on either side preserves this action and the rank. If $t$ eligible blocks are open at $Q$, then $r(Q)\ge n+t$.
\end{lemma}
\begin{proof}
Use the space spanned by the functions $w_{v,y}$ for $v\in\A$, where
\[
 w_{v,y}(x)(u)=\lambda_{xy}(vu),\qquad
 (\rho(a)w)(x)(u)=w(x)(au)\quad(u\in\A).
\]
The action takes $w_{v,y}$ to $w_{va,y}$ and is unital by construction and multiplicative by commutativity. Taking $u=v=1$ proves faithfulness by separation. Evaluation at all $u=p(\ell)$ is injective since these elements span $\A$. The vectors $w_{q(r'),y}$ span the space. In any basis these two maps give $P$ and $H$, respectively, and $M(a)=P\rho(a)H$. Taking $a=1$ shows that the dimension is $n$.

Restoring a whole block multiplies the products on its side by the coefficients of its $F_i$. These still span $\A$ since the block belongs to the family and has the identity as a base evaluation. The same function space and action therefore work. For the open blocks the rank equals that of the matrix of $\rho(\prod_i F_i)$ with the physical axes split as at $Q$ and the two matrix-index axes on opposite sides. Indeed, restoration multiplies this matrix on the left and right by copies of $P,H$ of full column and row rank, respectively. Restrict to the base labels and one change per side in one open block at a time, choosing nonzero residuals as in \eqref{eq:residual}. Eliminating the base block $I_n$ cancels all cross terms and leaves $t$ nonzero diagonal blocks by faithfulness. This proves the bound.
\end{proof}

For $A\subseteq K_i$ let $R_i(\rho,A)$ be the rank of $\rho(F_i)$ with $A$ and the first matrix index on the left. It is invariant under isomorphism of representations. If every other designated block is whole then
\begin{equation}\label{eq:internal}
 r(Q)=R_i(\rho,Q\cap K_i)
\end{equation}
for eligible $i$, including the two endpoint splits. In particular, changing the positions of eligible blocks leaves the underlying action available as long as the exterior cut stays fixed.

At a good cut with $t>0$, Lemma~\ref{lem:module} gives $n\le3$, so Lemma~\ref{lem:orbit} gives $s\le n$. Thus
\begin{equation}\label{eq:budget}
 s+t\le r(Q)\le4\qquad(t>0).
\end{equation}
The step $n\le3$ uses the presence of an open block.

\paragraph{Moving blocks to one side.}
Only one frozen group is needed to move blocks to its side. Let $B$ be the union of any other blocks of $\mathcal F$ disjoint from that group. If the group lies wholly on the left then $r(Q\cup B)\le r(Q)$. First specialize the blocks of $B$ at their base points on both sides of the cut. Restoring them on the left gives linear combinations of the old rows because the frozen products span $\A$ and the restored coefficients lie in $\A$. The operation on the right gives $r(Q\setminus B)\le r(Q)$ if the frozen group lies wholly on the right.

\begin{lemma}[Direction of change]\label{lem:switch}
Along nested cuts, keep the base points, algebra and union of designated axes fixed, including the axes of both frozen groups. For the algebra with a square-zero plane in Lemma~\ref{lem:orbit}, among the actions of dimension three the only possible change of type is from $E^*$ to $E$, at most once.
\end{lemma}
\begin{proof}
Compare any earlier and later cut. Fixing the intervening exterior coordinates to $z$ gives a map from the later function space to the earlier one, sending $w_{v,y}$ to $w_{v,(z,y)}$. These restrictions commute with the action. Together their images span the earlier space since every earlier generator occurs this way. Every vector of $E^*$ is killed by some nonzero element of the square-zero plane $\mathcal{N}$, whereas no vector of $E$ outside $\mathcal{N}$ has that property. Thus every module map $E^*\to E$ has image in $\mathcal{N}$, excluding $E$ earlier and $E^*$ later. The argument places no restriction on intervening ranks.
\end{proof}

\begin{samepage}
\begin{example}[A change can be essential]\label{ex:switch}
Over any field take $\A=K1\oplus \mathcal{N}$ with $\mathcal{N}=\langle u,v\rangle$ and $\mathcal{N}^2=0$. Specify a block on four binary axes by its multilinear coefficient polynomial
\[
 F=1+u(xy+wt)+v(x+y)(w+t).
\]
With the two matrix-index axes kept at opposite ends, the order $x,y,w,t$ gives successive ranks $3,5,4,4,3$ for $E$ and $3,4,4,5,3$ for $E^*$. For any singleton on the left the residual uses both $u$ and $v$. Their images span a plane in $E$ and a line in $E^*$. Transposition gives the ranks for a singleton on the right. The middle residual $v(x+y)(w+t)$ has rank one in either action. Thus every order fails in a fixed type, at its first or last internal cut.

Now take the seven-axis tensor $f(\ell F r')$ with $\ell,r'$ ranging over $1,u,v$ and $f$ over the dual basis. The order $\ell,x,y,f,w,t,r'$ gives $3,4,4,4,4,3$ at its internal cuts. While $f$ is on the right, the columns with $r'=1$ give the dual action and the others are duplicates or zero, since $f(r'\,\cdot)$ is a dual basis vector or zero. Once $f$ is on the left, the rows with $\ell=1$ give the regular action in the same way.
\end{example}
\end{samepage}

\section{Removing and restoring a block}\label{sec:repair}
Suppose no single-axis projection applies at $S$. For each $i\in\mathcal F$ let $\mathcal P_i$ list the isomorphism types of faithful actions of size at most three in which $K_i$ admits an order with $R_i(\rho,A)\le4$ for every prefix $A$, including both endpoints. Use the same algebra and field throughout, and store any one successful order per type. Section~\ref{sec:count} relates these lists to smaller intervals and auxiliary tensors.

\begin{theorem}[Deletion and repair]\label{thm:repair}
With the family of Lemma~\ref{lem:extract}, if $s\ge4$ then $S$ is unreachable. Otherwise the lists determine a block $K_*$ such that $J\subseteq Y=S\setminus K_*\subsetneq S$ and $S,Y$ have equivalent reachability from $J$. For every path to $Y$ with $m$ steps, the stored data give at most $72(m+1)$ trial words, each of length at most $3d$ on a component of $d$ axes. At least one is a path to $S$.
\end{theorem}
\begin{proof}
For $s=2$ each size-three action in Lemma~\ref{lem:orbit} contains $E$ as a summand. Thus every nonempty list contains $E$. There are at most two further types, one per character, so at most two distinct maximal lists under inclusion. For $s=3$ the tests for $E$ and $E^*$ agree on existence by transposition and reversal of the order.

For $s\le3$, before seeing any shortened path, choose $*$ maximizing the cardinality of $\G=\{i\in\mathcal F:\mathcal P_i\subseteq\mathcal P_*\}$. Any maximizer works. For $s=2$ at most two maximal lists together cover all $15$ indices, so $|\G|\ge8$. For $s=3$ some list contains all $36$ lists, so $\G=\mathcal F$.

Lemma~\ref{lem:proj} and \eqref{eq:cube} project any path to $S$ onto one to $Y$. Conversely, let $w$ be any successful order from $J$ to $Y$ with cuts $Q_j$ after $j$ steps. Throughout, $K_*$ stays on the right. Track the blocks indexed by $\G\setminus\{*\}$. They start on the right since the witness contains $J$, and finish on the left. For the rejection case $s\ge4$ suppose instead that a path to $S$ exists and track all of $\mathcal F$ without deletion.

\paragraph{Finding an interval.}
Write $q=q_s$ and let $u$ count the tracked blocks. Then $u\ge2q+5$. Each tracked block has at least two axes. At the first cut $a$ with $q$ tracked blocks completed, the one just completed was open at the previous cut. Thus at most five are still open by Lemma~\ref{lem:six}, leaving at least $q$ untouched. Let $b'$ be the last cut with at least $q$ untouched. Exactly $q$ are untouched there, since this count drops by at most one per step and ends at zero. Freeze the $q$ completed at $a$ as $\mathcal F_L$ and the $q$ untouched at $b'$ as $\mathcal F_R$. They remain on their respective sides throughout $[a,b']$.

Apply \eqref{eq:budget} to the tracked blocks whenever any are open in this interval. For $s\ge4$ none can be open, yet each of the $N_s-2q=6$ blocks outside the two groups would have to pass entirely through the interval, a contradiction. For $s\le3$ at most $4-s$ tracked blocks are open at any time in the interval. Excluding both groups and the blocks open at either endpoint leaves at least
\[
 u-2q-2(4-s)\ \ge\
 \begin{cases}1 & s=2,\\3 & s=3\end{cases}
\]
candidates untouched at $a$ and completed at $b'$. Each has a nonempty interval of open cuts, realizing all proper nonempty prefixes of its induced order.

\paragraph{Finding one usable type.}
We seek a candidate $i$ and a cut $Q_t$ where it is open, such that the action there works for its entire induced order. For $s=2$ take any candidate $i$ and designate just
\[
 \mathcal D=\mathcal F_L\cup\mathcal F_R\cup\{i,*\}.
\]
All other blocks, even open ones, remain part of the exterior. For $s=3$ designate all of $\mathcal F$ throughout. In this case at most one tracked block is open at a time and the star stays whole. Thus in both cases, whenever $i$ is open it is the only open designated block. By Lemma~\ref{lem:module} and \eqref{eq:internal} the action $\rho_j$ at such a cut satisfies
\[
 s\le \dim\rho_j\le3,\qquad R_i(\rho_j,Q_j\cap K_i)=r(Q_j)\le4 .
\]
The two endpoint tests hold in every such action by the base identity.

For $s=2$, if the regular action occurs, take that time $t$. The regular summand works at all other open cuts as well. Otherwise every action is $E\oplus K_\chi$. At consecutive open cuts either the exterior is unchanged, giving the very same action, or the internal split is unchanged. Two distinct characters cannot both work at that split. Indeed, they identify $\A$ with a product of two copies of the field. Put $s_j=\rk\chi_j(F_i)$ at the split, for $j=1,2$. Both are at least one by the base evaluation. The bounds $2s_1+s_2\le4$ and $s_1+2s_2\le4$ would force both to be one, contradicting the nonzero residual \eqref{eq:residual} in the regular action. Thus one type works throughout.

For $s=3$ all candidates use a common designation, so Lemma~\ref{lem:switch} allows at most one change among the observed types, even across gaps between candidates. Their intervals of open cuts are disjoint. At most one candidate can straddle a change, and we have at least three. Choose one with constant type and any of its open cuts.

\paragraph{Restoration.}
Put $B=K_i$ and $Z=K_*$. The type at the chosen cut $Q_t$ belongs to $\mathcal P_i\subseteq\mathcal P_*$. Split $w$ after step $t$, remove the axes of $B$ from both parts, and insert the stored orders for $B$ and then $Z$ at the gap. During the insertion the path goes from $Q_t\setminus B$ to $Q_t\cup B$ and then to $Q_t\cup B\cup Z$. The exterior remains fixed, and as each block is processed the other is whole. Thus \eqref{eq:internal} applies to both stored orders with the same action.

Fix the two frozen groups at $Q_t$. At every earlier cut $Q_j$ the right group is still on the right, so $r(Q_j\setminus B)\le r(Q_j)$. At every later cut the left group remains on the left, so $r(Q_j\cup B\cup Z)\le r(Q_j)$. These two applications of the one-sided movement rule cover the entire path, including cuts outside $[a,b']$.

\paragraph{The trial words.}
There is no need to identify the action at a cut. Try all family indices, all $m+1$ gaps of $w$ and all possible types. The number of index and type pairs is at most $15\cdot3$ for $s=2$ and $36\cdot2$ for $s=3$. Use the empty word for failed tests and keep both slots for $s=3$ even if they represent the same type. Each trial uses part of $w$ and two stored words of length at most $d$ each, giving length at most $3d$.

Merge identical words. Check each distinct word, even one from an inapplicable combination. It must list $S\setminus J$ without repeating an axis and give good cuts at all prefixes from $J$. For the choice established above, any stored successful orders of that type give a valid path.
\end{proof}

\section{Search tables, verification costs and reconstruction}\label{sec:count}
We first prove Theorem~\ref{thm:main} by constructing tables and counting their rows. We then give the input code, count field operations and zero tests, and bound rational intermediate sizes. Section~\ref{sec:general} uses the row bound in a separate analysis of machine time.

Until we combine the bounds, let $V$ be the axes of one component and $d=|V|$. To obtain the orders used in Theorem~\ref{thm:repair}, we distinguish tests by the dimension of the action. A test in dimension three is a separate interval problem with a direct query bound. A test in dimension two can use another table on the same component.

\subsection{Which orders go into the lists?}
For a size-three test of $B=K_i$, give $\rho(F_i)$ two new axes $\ell,r'$ of dimension three for its matrix indices. Keep each original axis $j$ with $n_j+1$ labels, including its base covector. Outside $B$ the tensor ignores these labels, so those axes only repeat columns when held on the right. Use boundaries
\[
 J=\{\ell\},\qquad H=\{r'\}\cup(V\setminus B).
\]
For $A\subseteq B$ the auxiliary cut at $J\cup A$ has rank $R_i(\rho,A)$, since the extra base labels contribute only linear combinations. At all base labels the matrix is $I_3$, so both boundary ranks and $h(J,H)$ are three. Proposition~\ref{prop:high} solves this interval in at most $|B|^4+1$ capped rank queries, including on failure.

\paragraph{Building the auxiliary train.}
Suppose the tensor under test is supplied by a train over the working field, with width $W$, largest physical dimension $M$ and $S$ scalar entries. Use the pivot $P$ of size $k\le4$ from the product representation. On the algebra of the block, $a\mapsto aP$ is injective. Extend $aP\mapsto\rho(a)$ linearly to a map $L$ from all $k\times k$ matrices to $3\times3$ matrices. We need
\[
 \rho(F_i)=L(F_iP)=\sum_{u,v=1}^k (F_iP)_{uv}\,L(E_{uv}),
\]
where $E_{uv}$ is a matrix unit. Each scalar $(F_iP)_{uv}$ is one contraction of the supplied train. Use the selected pivot row and column on $C,D$, the specified labels on $B$, and the base covectors elsewhere.

Run the $k^2$ contractions in parallel, using a separate copy of each state for each pair $(u,v)$. The first core starts all copies. Subsequent cores preserve the pair. After the original axes, append a core that reads the row index of $L(E_{uv})$ and a core selecting the column. This gives width at most $\max(3,k^2W)$. Doubling the original label count suffices for the base labels, so the number of entries is at most
\[
 2k^4S+9k^2+9\le512S+153 .
\]
Given the pivot, base covectors and endpoint matrices, each contraction entry is a dot product of length at most $M$ with weights from the base covector or a coordinate vector. Thus at most $2M(512S+153)$ additions and multiplications suffice to assemble the train.

If the train \emph{under test} has an encoding of $N$ bits as in Section~\ref{sec:encoding}, the auxiliary width is at most $16N+3$. There are at most $N+2$ axes of dimension at most $N+3$. Each ordinary cut test at threshold $j$ needs only coordinate choices in Lemma~\ref{lem:oracle}, at most $(N+3)^j$ per layer. Testing thresholds from five down to one, the number of candidate rows before basis selection over all queries for this one interval is at most
\[
 (N^4+1)\cdot 5(N+2)(N+3)^5\cdot 120(16N+3)^5.
\]
Section~\ref{sec:work} counts the field operations once the auxiliary train is built.

\paragraph{Filling the lists.}
For $s=3$ a single test of $E$ suffices. Reverse the successful word for the dual slot, or mark both as failures. Use the success flags of the two slots when comparing lists. They always agree, so keeping both preserves every inclusion used to choose $*$ even if the actions are isomorphic. For $s=2$ use the auxiliary test for every $E\oplus K_\chi$ with $\chi$ a character over the working field. There may be no such character. For the calculation from a spanning list over $\mathbb Q$ or a finite field, see Proposition~\ref{prop:chars}. It remains to supply the two-dimensional regular test.

\subsection{Reusable intervals}
For an integer $k\ge0$, call a tensor \emph{linked at $k$} if $h(X,Y)\ge k$ for all disjoint nonempty groups $X,Y$. In such a tensor suppose $D$ is a nonempty proper side with $r(D)\le k$. If $D\cup X\ne V$, then $h(D,(D\cup X)\compl)=r(D)=k$, so Lemma~\ref{lem:proj} gives $r(D\cap X)\le r(X)$. Taking complements gives $r(D\cup X)\le r(X)$ when $D\cap X\ne\varnothing$.

Let $L,R$ partition the exterior of an interior $B$, both nonempty and of rank at most $k$. If $X$ meets $L$ and misses at least one axis of $R$, first unite $X$ with $L$ and then intersect with $R\compl$. This gives
\begin{equation}\label{eq:boundary}
 r\big(L\cup(X\cap B)\big)\le r(X).
\end{equation}
Call a nonempty proper side $B$ of rank $k$ \emph{strong} if no cut of rank at most $k$ crosses it in four nonempty regions. For $r(B)=k$ a sufficient condition is $r(L\cup A)>k$ for every $\varnothing\ne A\subsetneq B$. Indeed, for a crossing cut, either it or its complement meets $L$ and misses part of $R$, so \eqref{eq:boundary} rules out rank at most $k$.

\begin{lemma}[Strong sides]\label{lem:strong}
Every block requiring a size-two test is a strong side of rank two in the original component. The test agrees at every prefix with an interval in that component.
\end{lemma}
\begin{proof}
Here $s=2$ and each $V_i$ in the family is $\A$. Each block of the family has rank at most two by factorization through $V_i$, hence exactly two since the component is linked at two. For $B=K_i$ choose distinct $j,h\in\mathcal F\setminus\{i\}$ and put $L=K_j$, $R_0=K_h$. Set $R=(L\cup B)\compl$, so $R_0$ lies in the right boundary $R$. By one-sided movement using $L$ we have $r(R)=r(L\cup B)\le r(L)=2$.

At every cut $L\cup A$ with $A\subseteq B$, freeze $L,R_0$ and designate only those two blocks and $B$. Setting $B$ to its base gives the same matrix at every split. Its rank is at most $r(L)=2$ by contraction at $L$. The action is faithful and therefore two-dimensional and regular by Lemma~\ref{lem:orbit}. By \eqref{eq:internal} we have $r(L\cup A)=R_i(E,A)$ for every $A\subseteq B$. This is strictly greater than two for nonempty proper $A$ by \eqref{eq:residual}. The sufficient condition above proves strength.
\end{proof}

\begin{lemma}[Reusing intervals]\label{lem:reuse}
For a tensor linked at $k$, any two pairs of nonempty boundaries of ranks at most $k$ with the same interior admit the same orders up to a fixed choice of reversal, for every width bound. On $d\ge2$ axes there are at most $4d-6$ strong sides, counting both orientations.
\end{lemma}
\begin{proof}
For boundary pairs $(L,R),(L',R')$ of $B$, swap the second pair if needed so that $L\cap L'$ and $R\cap R'$ are both nonempty. This is possible since the two-by-two incidence table has no empty row or column. Apply \eqref{eq:boundary} to $X=L'\cup A$ and then exchange the two pairs to obtain
\[
 r(L\cup A)=r(L'\cup A)\qquad (A\subseteq B).
\]
Swapping a pair complements the internal set and reverses the order, since complementary cuts have equal rank. Thus one can reuse either a successful order or a failure. This transfer requires no strength assumption.

Orient the strong sides away from one reference axis. They form a laminar family on the remaining $d-1$ axes. Add all singletons and the full set of those $d-1$ axes. The inclusion tree has $d-1$ leaves and at least two children at each internal node, hence at most $2(d-1)-1$ nodes. Counting both orientations gives the bound. For $d\le1$ there are no strong sides.
\end{proof}

At a target $S$ in an interval starting at $J$, every block $B$ requested by the regular test in dimension two satisfies $|B|<|S\setminus J|$. Indeed, it is one of at least $177$ disjoint nonempty blocks in $S\setminus J$.

\paragraph{Finding the intervals.}\label{par:catalogue}
We show how to list exactly the strong sides of rank two admitting such boundaries. Work in a single component. For distinct axes $i,j$ and a set $A$, seek the least side $U$ of rank at most two containing $A\cup\{i\}$ and omitting $j$. If any such side exists, the singleton pair $i,j$ witnesses its rank by linkage at two. Form the implications of Section~\ref{sec:paths} with $L=\{i\},R=\{j\}$. Close the forced left axes and $A$ under the arrows. This closure lies in every solution, so if a solution exists it avoids all forced right axes and has rank two. Check the requirements on the closure. Denote the result by $U_{ij}(A)$, using $V$ on failure.

Compute $U_{ij}(\{u\})$ for every triple with $i\ne j$. These sets suffice for two purposes.
\begin{enumerate}
\item Generate candidates by taking $\{u:|U_{ij}(\{u\})|\le t\}$ for all $i\ne j$ and $0\le t\le d$. To recover a strong side $B$, take $i\in B$, $j\notin B$ and $t=|B|$. For $u\in B$ the least side lies in $B$. For $u\notin B$, failure gives $V$. Any successful least side contains all of $B$ or else it crosses $B$. Thus its size exceeds $t$.
\item Reject a candidate if any computed set crosses it. This detects every crossing of $B$ by a side $X$ of rank at most two. Indeed choose $i\in B\cap X$, $u\in X\setminus B$, $j\notin B\cup X$. The least side is contained in $X$ and still crosses $B$, since it omits $j$ and every member of $B\setminus X$.
\end{enumerate}

Keep only nonempty proper sides of rank two passing both steps, removing duplicates. To find boundaries for $B$, try all pairs $i\ne j$ and check $U_{ij}(B)\setminus B$ and $U_{ij}(B)\compl$ for nonemptiness and rank at most two. Given valid boundaries $L,R$, take $i\in L$, $j\in R$. Then $U=U_{ij}(B)\subseteq L\cup B$. The first proposed boundary is $U\cap L$, whose rank is at most $r(U)$ by projection since $j\notin U\cup L$. The other has rank $r(U)$. Save one successful pair or discard the side if none exists.

\paragraph{Order of the intervals.}
Take \emph{all} strong sides of rank two that admit a pair of nonempty boundaries of rank at most two. For each such interior fix one pair. For $t=0,\ldots,d-1$ install a table for every one of these interiors of size $t$, preserving all earlier tables. Construct the full interval last. A request from Lemma~\ref{lem:strong} always refers to an earlier stage. Lemma~\ref{lem:reuse} gives the requested answer, reversing a saved word if needed and preserving a failure.

\subsection{Local rules and evaluation of the tables}
Fix an interval $(J,H)$, write $G=H\compl$ and call $S$ a target if $J\subseteq S\subseteq G$. A rule specifies a set of children $Y$ with $J\subseteq Y\subsetneq S$. For any word returned by a child it supplies a set of trial words for $S$. Choose rules as follows.
\begin{enumerate}
\item If $S=J$ or $r(S)>4$, use no children.
\item If a single-axis projection from $S$ is possible, choose one. With $i$ the removed axis, use the sole child $S\setminus\{i\}$ and append $i$ to the returned word.
\item Otherwise use successive rank gains to obtain a witness as in Section~\ref{sec:paths}. If fewer than $177$ maximal blocks are selected, use every child $S\setminus\{i\}$ for $i\in S\setminus J$. For each returned word try appending every axis of $S\setminus J$.
\item For at least $177$ blocks, use Lemma~\ref{lem:extract}. If $s\ge4$, use no children. Otherwise use the lists to choose the block of Theorem~\ref{thm:repair}. The sole child deletes that block, and its returned word gives the trial words of the theorem.
\end{enumerate}
For a given interval, these choices use ranks, witnesses, the earlier tables and the separate auxiliary tests. They require no answer to the current reachability question.

Two properties suffice for correctness. First, if $S\ne J$ admits a path, then some child admits a path. Second, for \emph{every} path to any child at least one of its trials is a path to $S$. For the branching rule, take the last axis of a path for the first property and append the missing axis for the second. The two single-child rules have these properties by projection and repair. A childless target distinct from $J$ is unreachable.

\paragraph{Which rows are used?}
Write $\mathcal C(S)$ for the children. Form the dependency sets starting at the final target,
\[
 X_0=\{G\},\qquad X_{u+1}=\{G\}\cup\bigcup_{S\in X_u}\mathcal C(S).
\]
These sets are increasing. A target first listed at depth $u$ has size at most $|G|-u$, since each step removes at least one axis. Thus $X_{|G|}$ is closed under taking children. Listing a target depends on the rules applied backwards from $G$. Reachability asks for a path forwards from $J$.

\paragraph{Success and failure.}
Use one row per target in $X_{|G|}$, filling the rows in order of increasing cardinality. Take the union of the trial sets from all successful children and include the empty word. Identical words count once per row. Keep any candidate that lists exactly $S\setminus J$ without repetitions and gives good cuts at all prefixes starting from $J$. Record failure if none passes.

By induction on $|S|$ every row reports failure exactly when $S$ is unreachable. At $J$ the empty word passes exactly when $J$ is good. For any other reachable target in $X_{|G|}$, a successful child exists by closure, the first property and induction. Whatever word was stored for that child, the second property supplies a passing trial. The final check ensures that every returned word is valid.

A row has at most $d$ children. Each child contributes at most $72(d+1)$ trials, each of length at most $3d$, by Theorem~\ref{thm:repair} or by single-axis extension. Including the empty word gives the bound $72d(d+1)+1$.

\subsection{Counting targets and assembling the order}
Call a target in $X_{|G|}$ a branch if it has at least two children. Fix an integer $a\ge0$ such that $h(J,H)+a\ge4$. Only the third rule can branch. Encode each branch by recording the axes added to $J,H$ in the witness that produced its blocks, and one representative per selected maximal block. Forced choices and closure under implications recover the target. Each side needs at most $a$ slots and the representatives at most $176$ slots. Allowing blanks, the number $f$ of branches satisfies
\[
 f\le(d+1)^{2a+176}.
\]
The bound also controls the nonbranching rows. Summing the numbers of children over $X_u$ gives at most $|X_u|+df$, so
\[
 |X_{u+1}|\le |X_u|+1+df,\qquad
 |X_{|G|}|\le1+|G|(1+df)\le\tabbound_{2a+176}(d).
\]
Grouping the targets in $X_{|G|}$ by cardinality counts each exactly once.

\begin{proof}[Proof of Theorem~\ref{thm:main}]\label{pr:upper}
For the full interval, $h(\varnothing,\varnothing)=1$ and we may take $a=3$. Each saved interval has nonempty boundaries, so $h(J,H)\ge2$ and we may take $a=2$. Lemma~\ref{lem:reuse} bounds the number of interiors by $c_d=\max(0,4d-6)$. Counting each interior once, the total numbers of branches and rows in this component are therefore bounded, respectively, by
\[
 (d+1)^{182}+c_d(d+1)^{180},\qquad
 \tabbound_{182}(d)+c_d\tabbound_{180}(d).
\]

To sum the row bounds over components, observe that for positive integers $u,v$,
\[
 \tabbound_e(u)+\tabbound_e(v)\le\tabbound_e(u+v).
\]
Indeed, increase both powers to $(u+v+1)^e$ and expand the right side. A single cross term $uv(u+v+1)^e$ absorbs the extra constant on the left. Since $c_u+c_v\le c_{u+v}$ and $\tabbound_{180}$ is increasing, $R(u)+R(v)\le R(u+v)$ as well. The components partition the axes into nonempty sets. Thus a single evaluation of $R$ at the total number of axes bounds all rows together. The per-row bounds also hold with this total in place of the component size.

Apply Lemma~\ref{lem:pad} with $4-b$ fresh labels and extend scalars to $K(t)$. If this tensor is zero, any permutation works. Otherwise take a nonzero entry and use the components of Lemma~\ref{lem:components}. A failure in any full component interval rules out an order for the whole tensor. If all of them succeed, concatenate their returned orders. This gives precisely the two alternatives at width four.

To evaluate a row, collect all cuts of its candidates, including those at both endpoints. Query each distinct cut once in this row. The capped answer $\min(r(S),5)$ determines whether $r(S)\le4$, the only rank comparison in the final check. Thus all choices of a passing word remain available. The next layer of rows can use these answers through the saved words and failures. With at most $3d+1$ cuts per candidate, summing over all table rows gives the stated query bound.

Each cut within a component has the same rank in the full padded tensor by Lemma~\ref{lem:components}. Extension preserves ordinary cut ranks, so every query can be answered over $K$. Removing the padding gives the same success or failure for the original width bound $b$ and preserves the successful permutation itself. Proposition~\ref{prop:verify} now realizes the unpadded tensor in that order over $K$.
\end{proof}

The order argument holds over any infinite extension of $K$. It also works at $b=0$ with four fresh labels. The train realization uses $b\ge1$ because bond dimensions are positive.

\subsection{Reading an input and evaluating an entry}\label{sec:encoding}
We now use $d$ for the total number of axes. Name the axes by their positions in the supplied order. Write the header $d,n_1,\ldots,n_d,w_1,\ldots,w_{d-1}$, followed by all cores in order, slice by slice and within each slice in row-major order. Encode a natural number $a$ as $1^\ell 0s$, where $s$ is the binary expansion of $a+1$ of length $\ell$, least significant bit first.

Use nonempty coefficient words with a reader that recovers each coefficient and leaves any following bits intact. For a reduced rational $p/q$ with $q>0$, write the sign bit $[p<0]$ and the natural codes of $|p|$ and $q$. For the length estimate in Proposition~\ref{prop:short} we use a particular finite-field code. Fix a list containing every element and encode $x$ by the bits $[a=x]$ in list order. Theorem~\ref{thm:gap} allows any finite-field code with a reader. Both languages in Theorem~\ref{thm:restricted} reject strings outside the encoding image.

\begin{corollary}[Arbitrary bit strings]\label{cor:bits}
The decoder rejects precisely the strings outside the image of the encoding. On any other string of $N$ bits it recovers the unique train with axes numbered in input order that encodes to that string. Its axis count, physical dimensions, bonds and individual coefficient word lengths are all at most $N$. For the rational code and for any code with a reader on a fixed finite field, this decoding can be done in polynomial time on a multitape Turing machine.

For $1\le b\le4$ the tables for the decoded train have at most $R(N)$ rows in total. They report failure exactly when $w(T)>b$. On success the returned order admits a train of width at most $b$ over the original field.
\end{corollary}
\begin{proof}
Parse the header and the declared entries, require positive axis count, dimensions and bonds, require the stream to end and compare the re-encoding to the input. Each integer or coefficient reader consumes exactly its word on a valid stream. Thus a valid train is recovered, with its bonds and entries unchanged up to naming the axes by position. Any nonempty suffix appended to its code causes rejection. Conversely, the comparison ensures that every accepted string is the code of the train returned.

The $\sum_{i=1}^d n_i w_{i-1}w_i$ entries use at least one bit each. Since all dimensions are positive, this bounds $d$, the physical dimensions and the bonds by $N$. Every coefficient word is a substring of the input. Theorem~\ref{thm:main} gives the result since $R(d)\le R(N)$.

For the time bound we must also handle short strings claiming very large dimensions. Read the integer words in binary. Cap the axis count at $N$ before reading the remaining header fields and cap the physical and bond dimensions at $N$ before using them as loop bounds. These caps do nothing to a valid input. Even on malformed strings the proposed list of cores has at most $N$ records, each with at most $N^3$ scalars.

Each scalar read leaves at most as many bits as before. For a finite field, compare prefixes against the fixed list of codewords. The reader property prevents one codeword being a proper prefix of another. For a rational, read the sign and two binary magnitudes and normalize by integer arithmetic. On malformed words the scans may give default values. Keep the resulting records only if the dimensions and entry counts are legal and printing the entire train gives the input bit for bit. All scans, normalizations and comparisons take polynomial time, and the equality test prevents false acceptance.
\end{proof}

\paragraph{Cost of one tensor entry.}
For an input of width $W$, apply the selected slices from right to left, storing each suffix vector. Each of $w_{i-1}$ entries at layer $i$ costs $2w_i$ operations with a zero accumulator. Thus a point evaluation costs at most $2dW^2$ field operations.

Over $\mathbb Q$ let $\Delta$ be the product of all input denominators, including repetitions. Then $\Delta\le2^N$ and
\begin{equation}\label{eq:point}
 \Delta T(x)\in\mathbb Z,\qquad |\Delta T(x)|\le 2^{2N}.
\end{equation}
In a layer with $h$ coefficient bits, clearing by its denominator product gives integers of magnitude at most $2^h$. Each incoming state has at most $2^h$ terms to sum. Multiply these bounds along the train. The same estimates apply to each suffix, with its own denominator product. A numerator of magnitude at most $2^a$ and a positive denominator at most $2^c$ take at most $2a+2c+11$ bits together. Thus a completed entry needs at most $6N+11$ bits.

For a partial dot product, use the product of the core and suffix denominators. After clearing, each summand has magnitude at most $2^{N+2N}$ and there are at most $N\le 2^N$ terms. Both denominator and cleared value therefore fit the exponent $4N$, giving $16N+11$ bits for every operand and result.

\subsection{Arithmetic and intermediate sizes of a sweep}\label{sec:work}
We count field operations and zero tests in Lemma~\ref{lem:oracle}, including candidate generation and the final readout. Indices, labels, data movement and bit operations are outside this count. Section~\ref{sec:general} gives a separate polynomial-time implementation for complete cuts using ranks of successive row prefixes.

\paragraph{Selecting the rows.}
Scan the columns of the candidate matrix. In each column $i$ with a nonzero entry choose the first such row $z$, save its \emph{original} row and labels, and replace every current row $y$ by $y-(y_i/z_i)z$, including the pivot row itself. Each residual vanishes on the pivot columns $J$ and differs from its original by an element of the span $P$ of saved rows. Restriction to $J$ is injective on $P$, since each new pivot residual vanishes on the old pivot columns and is nonzero at the new one. All residuals vanish at the end, so the saved rows span.

For a train of width $W$ with $d$ axes of dimensions at most $D$, use $g>j$ grid points. Put
\[
 k=j!W^j,\qquad m=(Dg+1)^j k,\qquad
 C=W^j\big(j(D(j+2)+1)+2\big).
\]
A layer has at most $m$ candidate rows of at most $k$ entries. Each new entry sums over at most $W^j$ tuples of right bond indices. For each tuple form the $j$ weighted core entries. Each costs at most $D(j+2)$ operations, allowing $j$ additions for the slots at a physical label, one multiplication and one addition to the sum. Multiply the $j$ results, multiply by the stored right entry and add to the accumulator. This costs at most $C$ operations per new entry.

In the pivot scan each column takes at most one zero test per row and three operations per cell. Finally at most $j!$ rows reach the left boundary, each with $j!$ signed terms. The total for one threshold is at most
\[
 \mathcal W_j(d,D,W,g)=d\big(mk C+km(1+3k)\big)+j!(2j!+1).
\]
For an $N$-bit train one may replace $d,D,W$ by $N$. In a complete cut every axis has a coordinate choice, so $g=1$ in the bound suffices without a grid over \emph{any} field.

\paragraph{Adaptive cut queries.}
To return a rank capped at five, test the thresholds in decreasing order and return zero if none succeeds. Thus an adaptive computation visiting $q$ cut queries costs at most $q\sum_{j=1}^5\mathcal W_j(d,D,W,1)$ for these sweeps. Each answer agrees with the true capped rank, so only the branches taken with those answers count. In particular, for the size-three test on $B$ in Section~\ref{sec:count}, use the auxiliary train built from a pivot of size $k_0$, with original dimensions at most $D$ and original width $W$. The bound becomes
\[
 (|B|^4+1)\sum_{j=1}^5
 \mathcal W_j\big(d+2,\max(3,D+1),\max(3,k_0^2W),1\big).
\]
This charge starts with the auxiliary cores and the query tree.

\paragraph{All the table queries.}
Let $D,W$ now bound the dimensions and width \emph{after} padding. For $1\le b\le4$, Theorem~\ref{thm:main} bounds the total cost of answering the cut queries of all the prepared tables by
\[
 R(d)\big(72d(d+1)+1\big)(3d+1)
 \sum_{j=1}^5\mathcal W_j(d,D,W,1).
\]
This includes the full interval and each saved interval in every component. They all query the same padded train. No component cores or arithmetic over $K(t)$ are needed to answer these queries. This bound excludes finding components and witnesses, choosing the rules and preparing their lists, including the separate auxiliary tests.

\paragraph{Including the rank tests that choose a rule.}
In a single component the graph of implications takes at most $q=1+d+d^2$ partial rank queries capped at five to obtain the base rank, the forced left axes and the arrows. We need only implications from the left when computing the least side and the selected maximal blocks. The final rank check for a least side costs one more query. Thus finding the intervals takes at most
\[
 d^3(q+1)+d^2(d+1)\big(1+d^2(q+3)\big)
\]
queries. The first term fills the list indexed by triples. For each candidate in the second term test its rank, check crossings against that list, and try boundary pairs, each costing a least side and two ranks.

For each table row, testing the target and the possible last axes costs at most $1+2d$ queries. Each of the $a$ rounds allowed for the witness costs at most $1+(d+1)^2$, by trying a gain on neither, one or both sides. Building the graph and reading the pivot size costs at most $q+1$ more.

Suppose the train is nonzero and connected over an infinite field, with $g\ge6$ distinct grid points. Allow $\sum_{j=1}^5\mathcal W_j(d,D,W,g)$ operations and zero tests per capped query on this train. When at least $177$ maximal blocks are selected, add the pivot search, coefficient sweeps and small-matrix tests of Section~\ref{sec:aux-time}. Count the auxiliary rank queries separately as above, once per block and type. There are at most $72$ such pairs. Reuse the answers for both selection and repair.

An interval with $|G\setminus J|<354$ never needs the large family rule. Once single-axis projection is ruled out, each of its $177$ disjoint blocks would need at least two axes of $S\setminus J\subseteq G\setminus J$ by Section~\ref{sec:paths}.

Take a uniform upper bound for the cost of any one row with witness budget $a$, including the path tests. Multiply by $\tabbound_{176+2a}(d)$ to obtain an interval bound $I_a$. The full and saved intervals together cost at most $I_3+\max(0,4d-6) I_2$ in addition to finding the intervals. This count excludes index manipulation, character enumeration and construction of the auxiliary cores.

\paragraph{Sizes over the rationals.}
For Lemma~\ref{lem:oracle} on an $N$-bit rational train put $\Sigma=\{0,\ldots,j\}$, $H=j(2N+2jN)$ and $u=j!N^j$. Each menu weight has magnitude at most $2^{2j}$, being a coordinate weight or a sum of at most $j$ grid values. For a suffix with denominator product $D'$, each row entry is a product of $j$ weighted contractions. Clearing by $(D')^j$ gives integers of magnitude at most $2^H$, since each contraction uses at most $N$ layers. This holds before selecting independent rows. A minor of size $r\le u$ clears by $(D')^{jr}\le2^{Nju}$ and the cleared determinant has magnitude at most $2^{u^2+Hu}$. Its reduced word therefore takes at most $2(u^2+Hu)+2Nju+11$ bits. For the final signed sum of $j!$ entries one obtains $2(j^2+H)+2Nj+11$ bits.

Over $\mathbb Q$ with the grid above, restrict an original row to $J$ and one extra coordinate. It is a combination of the restricted saved rows and the last unit row. By injectivity on $J$, the coefficient of the unit row is the residual at the extra coordinate. This holds for empty $J$ and gives zero for a repeated coordinate. Choose a basis from the spanning rows, then select columns on which that basis is nonsingular. Clear by $(D')^j\le2^H$. Cramer's rule in dimension at most $u+1$ bounds the residual word length by $E=4((u+1)^2+H(u+1))+11$. Each quotient takes at most $Q=8E+11$ bits, the product at most $4(Q+E)+11$, and the updated entry at most $E$.

To cover the intermediate values in candidate generation, call a rational bounded at exponent $a$ if it can be cleared by a positive integer at most $2^a$ to an integer of magnitude at most $2^a$. Set $F=2N+2j$. Within a core, clear all entries by the same denominator product. Each partial sum forming a weighted core entry is bounded at exponent $F$, allowing $N$ for the cleared entries, $2j$ for the weights and $N$ for the number of summands. A partial product of at most $j$ factors uses exponent at most $jF$. Bringing in the stored right entry adds at most $H$. The terms for all right tuples now have a common denominator, and summing up to $N^j$ terms adds at most $Nj$ to the exponent. The final readout needs at most $j^2$ extra for $j!$ terms.

Hence with $A=F+jF+H+Nj+j^2$, every operand and result in the sweep, including the pivot updates, has word length at most
\[
 (4A+11)+4(Q+E)+11 .
\]
The bound also applies to complete cuts, whose menus are independent of the grid.

\subsection{Constructing a train in a prescribed order}\label{sec:recovery}
Return to the original train, without padding. The matrices in Proposition~\ref{prop:verify} can be too large to write down. We use the exact TT-cross formula \cite[Theorem~2 in the preprint]{ds} and count the work of finding the required nonsingular submatrices by complete-cut sweeps. Here we store samples within each layer. Section~\ref{sec:emit} bounds machine time for a separate implementation.

\begin{proposition}[Reconstruction with minimal bonds]\label{prop:short}
Let the supplied train have width $W$, with $d$ axes of dimensions at most $D$. Fix $b\ge1$. Given any successful permutation $\pi$, the procedure below constructs an exact train over the original field with bond dimensions $\max(1,r(P_t))$ simultaneously for all $0\le t\le d$. Its count of field operations and zero tests is polynomial in $d,D,W$ for fixed $b$.

For an input of $N$ bits with the rational code or the finite-field list code of Section~\ref{sec:encoding}, the output has length at most
\[
 N+N(2b+3)+Nb^2M,\qquad
 M=\begin{cases}
 4(b^2+2Nb)+11 &\text{over }\mathbb Q,\\
 \text{length of the fixed list} &\text{over a finite field}.
 \end{cases}
\]
The length counts the train alone, with its positions identified with the original axes by $\pi$.
\end{proposition}

\begin{proof}
Test the empty cut at threshold one. On failure $T=0$, so use zero cores with every bond one. Otherwise begin with the unique empty row index. Suppose we have chosen $p$ basis rows at the previous prefix and now add axis $i$.

\paragraph{Choosing the next minor.}
At an internal cut $P_t$ test sizes $b,b-1,\ldots,1$ until a minor is found. Its size $r$ is the cut rank, since $\pi$ is successful. The retained labels of Lemma~\ref{lem:oracle} give $r$ row tuples and $r$ column tuples. At axis $h$, the coordinate covector $u_h(a,a)$ gives the label of row $a$ if $h\in P_t$ and of column $a$ otherwise. This uses at most $r\sum_i n_i$ zero tests.

Evaluate and store the $r^2$ entries of this submatrix $A$ from the supplied train. The corresponding full rows give the next basis. The row and column sets chosen at consecutive cuts need not be nested.

\paragraph{Writing the core.}
For each previous row and each label $v$ of axis $i$, append $v$ to that row index. Evaluate the resulting row on the same $r$ selected columns and store the values as a column $y$. Solve
\[
 A^\top c=y
\]
by Cramer's rule and write $c^\top$ as the corresponding row of the new slice. The full extended row lies in the new basis span, and restriction to the selected columns is injective there. Thus the computed coefficients work on every column. On the final axis use the tensor entries directly. This also covers $d=1$. The expansion in Proposition~\ref{prop:verify} proves exactness and the cut lower bounds prove minimality.

\paragraph{Arithmetic count.}
Abbreviate $V_j=\mathcal W_j(d,D,W,1)$ and put $P=2dW^2$. After the point evaluations each coordinate of $c$ costs at most $L_r=2r!(r+2)+1$ operations. For each of two determinants form each permutation product starting at one, apply its sign and add it to the sum. Then divide. For a core of physical dimension $m$ this gives $r^2P+mp(rP+rL_r)$ operations after minor selection, or $mpP$ at the last core. Charging both bounds at every layer and including all searches and the initial zero test gives a total of at most
\[
 V_1+d\left(\sum_{j=1}^b V_j+bdD+b^2P+Db(bP+bL_b)+DbP\right).
\]
The cap on minor sizes keeps this count valid even for an unsuccessful permutation, where the reconstruction need not be exact.

\paragraph{Rational sizes.}
Sections~\ref{sec:encoding} and~\ref{sec:work} bound the point and sweep calculations. In the determinant formulas all entries of $A$ and $y$ come from $T$, with the same denominator $\Delta$ from \eqref{eq:point}. A product of $h\le r$ entries clears by $\Delta^h$ to magnitude at most $2^{2Nh}$. Every partial sum of signed permutation products clears by $\Delta^r$ to magnitude at most
\[
 r!\,2^{2Nr}\le2^{b^2+2Nb}.
\]
The common denominator cancels in the quotient. The bound thus applies to its reduced numerator and denominator. Every operand and result in these Cramer calculations uses at most $M$ bits, as do the point values in the last core.

\paragraph{Output length.}
Finite-field coefficients have the prescribed list length. The codes of $d$ and the physical dimensions still take at most $N$ bits. Each internal bond takes at most $2b+3$ bits. Since $\sum_i n_i\le N$, at most $Nb^2$ coefficients are needed. Corollary~\ref{cor:bits} recovers this train in the new order, preserving the bonds and all tensor values under the stated identification.
\end{proof}

\section{Packing and verification on deterministic trains}\label{sec:hard}
For a unary instance of \textsc{3-Partition} \cite[Section~4.2, Theorem~4.4 and problem SP15]{gj}, take $m\ge1$, a positive integer $B$, and positive weights $a_1,\ldots,a_{3m}$ with $\sum_i a_i=mB$ and $B/4<a_i<B/2$. Encode $B,a_1,\ldots,a_{3m}$ in order, writing each $n$ as $1^n0$. The number of weights determines $m$. A packing groups the indices into triples of sum $B$. Equal weights retain distinct indices.

To prove Theorem~\ref{thm:restricted}, we first construct a binary tensor using three matchings, with colors $0,1$ and a neutral color $\nu$. An order of width five will have to allocate disjoint portions of a clock path to the items. A packing will give just such an order.

\paragraph{Paths.}
A clock path from $s$ to $t$ has $m$ bins of edge word $(0,1)^B\,0$. Consecutive bins are separated by a single step of two parallel edges of colors $1,\nu$. Each item $a$ has its own disjoint path with edge word
\[
 1\,(\nu,1)^4\,(\nu,0,\nu,1)^a\,(\nu,1)^4 .
\]
The edges of each color form a matching. Each vertex other than $s,t$, including both ends of every item path, is ordinary and has one binary axis. Each endpoint $s,t$ has three binary axes. The clock has $2mB+2m-2$ internal vertices and an item has $4a+18$ vertices, so there are $6mB+56m+4$ axes.

\begin{center}
\begin{tikzpicture}[x=0.86cm,y=0.58cm,font=\small]
\node[anchor=east,ink] at (-.45,2) {Clock};
\node[anchor=east,ink] at (-.45,0) {Item};
\foreach \i/\c in {0/0,1/1,2/0,3/1,4/0}{
\draw[ink,very thick] (2*\i,2)--(2*\i+1.55,2);
\node[ink,above] at (2*\i+.775,2) {$\c$};
}
\foreach \i/\c in {0/1,1/0,2/1,3/0,4/1}{
\draw[jade,very thick] (2*\i,0)--(2*\i+1.55,0);
\node[jade,below] at (2*\i+.775,0) {$\c$};
\draw[black!26,dashed] (2*\i+.775,.18)--(2*\i+.775,1.82);
}
\foreach \i in {0,...,3}{
\draw[ochre,very thick] (2*\i+1.55,0)--(2*\i+2,0);
\node[ochre,above] at (2*\i+1.775,0) {$\nu$};
\draw[ink,very thick] (2*\i+1.55,2)--(2*\i+2,2);
\fill[ink] (2*\i+1.775,2) circle (2pt);
\fill[jade] (2*\i+1.55,0) circle (1.6pt);
\fill[jade] (2*\i+2,0) circle (1.6pt);
}
\end{tikzpicture}

\small\emph{Clock steps (top) and the active part of an item of weight two (bottom).}\\
\small Dashed lines align demands in the active part of the item with clock positions. The displayed order advances once at each $\nu$ edge.
\end{center}

\paragraph{Coefficients.}
The endpoint word $(u,v,w)$ encodes $q=2(v\mathbin{\mathrm{xor}}u)+(w\mathbin{\mathrm{xor}}u)$. Values $q=0,1$ encode color zero with endpoint bit $q$, and $q=2,3$ encode colors $1,\nu$. Write $G_q$ for the indicator of the two complementary words giving $q$. These four tensors have disjoint supports and each has rank two across every proper nonempty split of its bits.

A coefficient is one exactly when the two endpoint colors agree and the following constraints hold for that color alone. For colors $0,1$ require equality along each edge and fix every unmatched ordinary vertex to the color bit. For $\nu$ require inequality along each edge and leave unmatched ordinary vertices free. Other entries are zero. This is meaningful over every field.

\begin{lemma}[Separated endpoints]\label{lem:separate}
When the endpoints are whole and opposite, with $b_c$ crossing edges of color $c$, the rank is
\begin{equation}\label{eq:colors}
 2^{b_0}+2^{b_1}+2^{b_{\nu}}.
\end{equation}
Thus a good cut for width five has at most two crossing edges, with distinct colors if two.
\end{lemma}
\begin{proof}
Both sides separate the three colors, giving a direct sum. Within a color all edge factors are independent. A crossing edge gives a permutation matrix of rank two, and every one-sided factor contributes one. For color zero the independent vectors $G_0,G_1$ embed the endpoint bit injectively.
\end{proof}

\begin{lemma}[Central cuts]\label{lem:guards}
In every order of width at most five, all cuts with at least seven ordinary vertices on each side have the endpoints whole and opposite in a consistent orientation.
\end{lemma}
\begin{proof}
We first work with a cut of rank at most five, writing $S$ for its row side. Suppose one endpoint $A$ is split and the other endpoint $A'$ has at most one bit in $S$. If $S$ contains at least seven ordinary vertices, we will obtain a $6\times6$ submatrix of determinant one. We impose no lower bound on the number of ordinary vertices on the column side.

\emph{Choosing a vertex.} For $c=0,1$ let $m_c$ count crossing edges of color $c$ with both ends ordinary. Fix both endpoint words to a common representative of label $0$ for $c=0$ or label $2$ for $c=1$. Give each of the $m_c$ edges an arbitrary common bit at its two ends, independently. Set both ends of every other color-$c$ edge to zero and each unmatched ordinary vertex to $c$. These choices are consistent since the edges of color $c$ form a matching. The row and column restrictions of the resulting assignments give an identity submatrix of size $2^{m_c}$. The fixed endpoint words force color $c$ even when split, and different choices disagree across some crossing edge. Hence
\[
 2^{m_c}\le r(S)\le5,\qquad m_c\le 2\quad(c=0,1).
\]

Exclude from $S$ the row ends of those crossings and the ordinary neighbors of $s,t$. At most $2+2+2=6$ vertices are excluded. Take a remaining ordinary vertex $v$. Every edge of color $0$ or $1$ incident to $v$ has its other end ordinary and in $S$. The path words show that $v$ has at least one such edge. If it has both, their other ends are distinct, since the only parallel colors are $1,\nu$.

\emph{Ordering the colors.} We choose one assignment of the ordinary bits for each color, satisfying its constraints on ordinary vertices. We order the colors so that the ordinary row bits of each assignment rule out every earlier color.

If $v$ has a color-$1$ edge, use the order $0,1,\nu$. Otherwise use $1,0,\nu$. Start with the constant assignment $c$ for each $c=0,1$. If $v$ has just one of these two colors, it is unmatched in the first color, so the second assignment violates the first at $v$. If it has both, change the color-$1$ assignment to zero at both ends of the color-$1$ edge at $v$. The matching property preserves the color-$1$ constraints, while the color-$0$ neighbor of $v$ still has bit one. This breaks the color-$0$ equality within $S$.

For $\nu$, alternate bits along each path. This satisfies the neutral inequalities and violates every color-$0$ or color-$1$ equality at $v$. If $v$ is unmatched in one of these two colors, choose the phase of the alternation to violate its required bit there as well.

\emph{The minor.} Within each color the ordinary assignment determines both endpoint labels. In color zero each label equals the bit of the adjacent ordinary vertex. In colors $1,\nu$ the labels are $2,3$, respectively. At $A'$ choose one representative per color. If there is a row bit, use complementarity to set it to zero in all three representatives. At $A$ use both complementary representatives, indexed by their first bit $b$. This gives six full assignments $x_{i,b}$ of coefficient one, where $i=1,2,3$ follows the color order above. Use their restrictions as rows and columns in this order to form
\[
 M_{(i,b),(j,d)}=T\bigl(x_{i,b}|_S,\,x_{j,d}|_{S\compl}\bigr),
 \qquad
 M=\begin{pmatrix}I_2&*&*\\0&I_2&*\\0&0&I_2\end{pmatrix}.
\]
Indeed, any row bit of $A'$ is zero in all six assignments. The mixed word there therefore equals the column word, so a nonzero entry requires the column color. For $i>j$ the ordinary row bits exclude it. For $i=j$ all ordinary bits agree, fixing the required label at $A$. If $b\ne d$, the split at $A$ mixes nonempty parts of complementary words and yields neither representative of that label. Thus the diagonal blocks are identities and $\det M=1$ over every field, contradicting the rank bound.

\emph{Orientation.} At any cut with at least seven ordinary vertices on each side, a split endpoint is now impossible. Indeed, we can transpose the cut if necessary so that at most one of the three bits of the other endpoint is on the row side.

Immediately after the first endpoint bit in the order, its endpoint is split and the other lies wholly on the column side. The same argument shows that fewer than seven ordinary vertices precede that bit. Reversing the order transposes the cuts, so fewer than seven ordinary vertices follow the last endpoint bit. Thus every central cut has endpoint bits on both sides and neither endpoint split. The whole endpoints are opposite, and nested prefixes keep the same endpoint on the left.
\end{proof}

\begin{proposition}[Packing equivalence]\label{prop:packing}
Over any field, the tensor has an order of width at most five exactly when the instance has a packing. Every such order yields a packing and has width exactly five. A packing gives a single order that works over every field.
\end{proposition}
\begin{proof}
\emph{From an order to a packing.} Reverse a successful order if necessary so that $s$ is on the left at central cuts. Item $i$ is \emph{active} when the number of its vertices read lies between $9$ and $9+4a_i$ inclusive. At least nine of its vertices then remain unread, so Lemma~\ref{lem:guards} applies throughout the active period.

The clock and the active item must each have a crossing edge. By \eqref{eq:colors} there is exactly one of each, the colors differ, and the rank is five. No other item is open. The clock cannot be at a separator. Its read vertices form a prefix from $s$, and those of the item form a prefix from one end. This holds even at the neutral edges between demands.

Let $p$ count the internal clock vertices read, whether or not they form a prefix. This count never decreases and increases by at most one per step. During the active period of item $i$, the crossing clock step has index $p$, starting at zero. Put $Q=2B+2$. Since $p\bmod Q\le2B$ throughout that period, the bin index $j_i=\lfloor p/Q\rfloor$ stays fixed in $\{0,\ldots,m-1\}$.

At the demand counts $9+2r$ for $0\le r\le 2a_i$, the item colors alternate $1,0,\ldots,1$ from either end by symmetry of the word. The clock colors therefore alternate $0,1,\ldots,0$, giving $p\bmod 2=r\bmod 2$. For the clock positions $p_i^-,p_i^+$ at the first and last demands we obtain
\[
 p_i^+-p_i^-\ge2a_i,\qquad
 [p_i^-,p_i^+)\subseteq [j_iQ,j_iQ+2B).
\]
The active periods are disjoint in time. By monotonicity of $p$ the half-open intervals on the left are disjoint even if consecutive items share an endpoint position or the clock is read out of order in the gaps. Thus $2\sum_{i:j_i=j}a_i\le2B$ in each bin $j$. The total weight forces equality, and the strict size bounds force three items per bin.

\emph{From a packing to an order.} Read the bits of $s$, then process the bins in order. Within each bin read the items in index order, each from its first vertex. For weight $a$ advance the clock once just after reading each of the vertices numbered $10,12,\ldots,8+4a$. At each advance the crossing item edge is neutral. Between advances the nonneutral item color is opposite to the clock color. This uses $2a$ advances and starts and ends on clock color zero.

Each bin uses exactly $2B$ advances. Between bins, with no item open, read two internal clock vertices to expose the parallel edges and then reach the first zero of the next bin. This accounts for all $2mB+2(m-1)$ internal vertices. Finish with the bits of $t$ in reverse order. Inside either endpoint block the smaller side has at most two bits, giving rank at most four. All other cuts have rank at most five by \eqref{eq:colors}. This order depends only on the packing, so it works over every field.
\end{proof}

\subsection{A train with six states at every internal cut}
The supplied order reads the bits of $s$, the items in index order, the internal clock vertices in sequence, and the bits of $t$ in forward order. Each item is read consecutively from its first vertex. While we read the items the clock stays at its first zero. At most one item edge crosses, so the rank is at most six by \eqref{eq:colors}. During the clock traversal only the clock contributes crossings, giving rank at most five even at a separator. Inside either endpoint the rank is at most four. The first item's eleventh edge has color zero for every positive weight. Thus after the first $3+11=14$ axes the rank is $2^2+1+1=6$.

We now realize these coefficients with six states at \emph{every} internal bond. This constant shape lets us write each core by a lookup depending only on local data. Number the states $0,\ldots,5$ and use state zero at both boundaries. A transition on a given bit has weight one and all other entries of its row are zero. A failed check gives a zero row. We describe the transitions on reachable states. Complete unused rows by a fixed deterministic rule for each local table.

\paragraph{Left endpoint and items.}
Read the three bits $(u,v,w)$ of $s$, storing first $u$, then $2u+v$, then the base state for the endpoint label $q$ in the table below.
\[
\begin{array}{c|rrrr}
 q&0&1&2&3\\ \hline
 \text{base state}&0&1&2&4\\
 \text{state with a pending one}&3&5&3&5
\end{array}
\]
Throughout the items we retain $q$. For $q=0,1$ this label already gives the bit at $s$ on the first clock edge. The pending bit in the table is the bit read on a crossing edge of the \emph{current item} if that edge has the selected color. Thus at cut $14$, where two edges of color zero cross, $q$ gives the clock bit and the choice of row gives the item bit for $q=0,1$.

Use the base state if the item bit is absent or zero, and the last row if it is one. The incoming item edge color distinguishes the two uses of state $3$ and of state $5$. For color zero the label is $0$ or $1$, for color one it is $2$, and for $\nu$ it is $3$.

At each vertex, if the incoming edge has the selected color, compare its stored bit to the current bit, requiring equality for colors $0,1$ and inequality for $\nu$. If neither incident edge has the selected color, enforce the unmatched-vertex rule. Store the current bit when the outgoing edge has the selected color. Otherwise return to the base state. Thus each completed item leaves the same base state as at its start, provided every check passes.

\paragraph{Clock and right endpoint.}
Write $c=0,1,2$ for colors $0,1,\nu$. At a clock step use state $2c+e$, with $e$ the bit on the crossing edge of color $c$ or zero if there is none. There is at most one such edge even at a double step. The first step has color zero, so the base state already has this meaning. Use the same vertex checks and update the bit at each step. At the last step, again of color zero, the state determines the required label $q$ of $t$.

On reading the first bit $u$ of $t$, retain only the required pair
\[
 \bigl(u\mathbin{\mathrm{xor}}\lfloor q/2\rfloor,\,
       u\mathbin{\mathrm{xor}}(q\bmod 2)\bigr).
\]
Store a pair $(v,w)$ as $2v+w$. Check and discard its bits in turn, ending in state zero. These transitions give exactly one accepting path for each tuple satisfying the constraints and none for any other tuple. They therefore realize the prescribed tensor over every field.

For $b\ge5$ apply Lemma~\ref{lem:pad} with $b-5$ fresh labels. The physical dimension becomes $b-3$ and all internal bonds become $b+1$. The cut after axis $14$ still attains the full bond dimension. Proposition~\ref{prop:packing} gives the optimum $b$ in the packing case and $b+1$ otherwise. Both choices of optimal order, from a packing or from the supplied order, are independent of the field.

\subsection{Writing the train in polynomial time}\label{sec:machine}
We use polynomial-time many-one reductions on bit strings, with time measured on deterministic multitape Turing machines. Two issues remain. The reduction must handle malformed strings, and it must write the full train including the header.

\paragraph{The source language.}
The unary version of \textsc{3-Partition} is NP-complete \cite[Section~4.2 and problem SP15]{gj}. To specify the encoding used in the formal proof, start with the unary records of \cite{cslib}, which store the list of weights, $m$ and $B$. Let $D(s)$ replace each bit $x$ by $1x$ and append a zero. The record for a list of length $k$ has code
\[
 D\big(D(1^{a_1})\cdots D(1^{a_k})\big)\,D(1^m)\,1^B.
\]
If the list length differs from $3m$, send the record to the empty string. Otherwise write $B$ and the weights using the runs $1^n0$ above. The count check is essential because the string omits $m$. In the reverse direction, doubling every one turns the runs into a list of delimited unary numbers. Read this list, check that printing the runs reproduces the input, and recover $m$ by dividing the number of weights by three, rounding down. A failed parse gives an invalid record. The record validity checks include the exact count $3m$. Each translation preserves both yes and no instances. They use only scans, delimiters and unary counts, all computable in polynomial time.

Check all the instance conditions before constructing the train. On any failure substitute $B=15$ and weights $4,4,4,6,6,6$. This is a valid no instance since the weights are even. We now have a valid instance on every input, and it admits a packing exactly when the original string belongs to the source language.

\paragraph{The output.}
Compute $d=6mB+56m+4$. Write its natural code, then $d$ copies of the code for $b-3$ and $d-1$ copies of the code for $b+1$. The six endpoint cores have fixed words for the fixed target and coefficient code. For each remaining core the finite table of transitions depends only on the two incident sets of colors and on whether the vertex belongs to an item or to the clock. The table includes missing edges at the ends of items. Padding is fixed. Thus each table entry can store the entire core in the slice and row order of Section~\ref{sec:encoding}.

Number item edges from one. Edge $j$ is neutral for even $j$. For odd $j$ it has color zero if $9\le j\le9+4a$ and $j\equiv3\bmod 4$, and color one otherwise. Number clock steps from zero. Step $j$ is double if $j\bmod(2B+2)=2B+1$ and has the color of its parity otherwise. These tests suffice to look up the core words. Write the three left endpoint cores, the items in index order, the clock interior and the three right endpoint cores.

On an input of length $n$, all counts used by the validity tests and by these loops are polynomially bounded in $n+1$. Unary addition, multiplication, comparisons and remainders take polynomial time by repeated scans. Repeated division by two gives the binary digits for the header. The loops and concatenations have polynomial length, so the entire map runs in polynomial time. No reader or field arithmetic is needed to print the two fixed coefficient words.

For an explicit length bound, write $p=b-3$, $W=b+1$ and let $L$ be the larger of the two coefficient word lengths. A natural code for $h$ has length at most $2h+3$. Each core has at most $pW^2$ entries. Thus the output uses at most
\[
 d\big(2p+2W+8+pW^2L\big)+3
\]
bits. On a valid input $n=B+mB+3m+1$ and $B\ge3$, giving $d\le13n$. The substitute has $296$ axes. Hence $d\le\max(13n,296)$ on every input.

\paragraph{Hardness for both languages.}
The words just printed are exactly the encoding of the padded six-state train. By Corollary~\ref{cor:bits}, decoding recovers the same cores and bonds, with axes named by position in the supplied order. Relabeling axes carries each prefix to the corresponding prefix and preserves its rank. For each source string the same permutation of positions is therefore optimal over every field. The decoded train satisfies all the input restrictions of Theorem~\ref{thm:restricted}, with optimum $b$ on yes instances and $b+1$ otherwise. This proves NP-hardness of both languages in that theorem by the same polynomial-time map.

\subsection{Verifying the restricted language}\label{sec:np}
A proposed order tells us which cuts to check. To verify each cut of a deterministic train we can search for a nonzero minor by tracking a fixed number of paths.

\paragraph{A finite alphabet for the cores.}
Fix a physical dimension $p\ge1$ and an internal bond dimension $W\ge1$. Put $Q=\{0,\ldots,W-1\}$ and let $\bot$ denote failure. A letter of the alphabet $\Lambda$ assigns to each physical label $x$ a map
\[
 f_x\colon Q\longrightarrow Q\cup\{\bot\}.
\]
Failure persists. A word $u$ of $d\ge2$ letters describes a deterministic train. In the slice for $x$ put a one in position $(q,q')$ exactly when $f_x(q)=q'$. At the first core keep only the row for state zero, and at the last keep only the column for state zero. Starting in zero, the path contributes one exactly if it ends in zero.

Conversely, in each row of a deterministic zero-one core record the column of its one, or $\bot$ for a zero row. Identify each exterior state with zero and fill unused rows arbitrarily. Thus writing out the train of a word, including the header, gives exactly the set of codes of deterministic zero-one trains of this shape. Unused entries in the two boundary letters need not be unique.

\begin{lemma}[A finite-state cut test]\label{lem:finite-cut}
Fix $K,p,W$ and $k\ge1$. Mark each letter of $u$ by a bit indicating membership of its axis in a set $S$. A deterministic finite-state test in the \emph{supplied} order decides whether $r(S)\ge k$. Its state is a subset of a set of $(W+1)^{k^2}$ arrays.
\end{lemma}
\begin{proof}
For a $k\times k$ minor choose $k$ physical labels at each axis. For axes in $S$ the choice is indexed by the row, and elsewhere by the column. These choices describe precisely the selections of $k$ row tuples and $k$ column tuples, allowing repetitions.

Keep a set of $k\times k$ arrays of path states in $Q\cup\{\bot\}$. Initially the only array has every entry zero. At a letter consider every current array $A$ and every tuple of labels $(x_1,\ldots,x_k)$. Insert into the next set the array with entries
\[
 A'_{ij}=
 \begin{cases}
 f_{x_i}(A_{ij}) &\text{at a marked letter},\\
 f_{x_j}(A_{ij}) &\text{otherwise},
 \end{cases}
 \qquad f_x(\bot)=\bot .
\]
Sharing the label along each row or column makes each update consistent with the same choice of row and column tuples. By induction the set contains exactly the simultaneous path states for all choices so far, since each axis occurs once.

In a final array replace each state zero by one and all other entries by zero. Accept if some resulting matrix has nonzero determinant in $K$. These are exactly the selected submatrices, so the minor criterion proves the claim.

There are $2^{(W+1)^{k^2}}$ possible sets of arrays. The transitions use only the letters and marks. The acceptance table may depend on $K$, since it records whether determinants vanish in $K$. For each fixed field this is a finite Boolean table. The machine needs no field arithmetic during a scan.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:restricted}]
Take $p=b-3$ and $W=k=b+1$. The witness consists of a word $u$ over $\Lambda$ and a list of positions specifying the proposed order. Check that $d=|u|>14$. Write out the train of $u$ and compare the entire bit string with the input. Each letter needs only a fixed lookup for its first, interior or last core. This equality checks the shape, entries and encoding even on malformed inputs, without invoking the coefficient reader.

Mark the first $14$ supplied positions and require the test of Lemma~\ref{lem:finite-cut} to accept. The supplied bond gives the upper bound $b+1$, so acceptance certifies equality. Check that the proposed list has length $d$ and contains every position, hence is a permutation. For each prefix mark its members in the supplied order and require the test to reject. This means precisely that every prefix rank is at most $b$. We can include both endpoint cuts since their ranks are at most one.

Thus an accepting witness gives membership in the restricted language. Conversely any member supplies letters by the row construction above, and any successful order gives the required list. In particular this verification covers trains outside the image of the packing reduction.

Number the letters in a fixed enumeration. Start both letter numbers and positions at zero. Encode both lists by concatenating their unary numbers, each delimited by $D$ from Section~\ref{sec:machine}. Delimit the whole letter list once more and append the position list. For an input of length $n$ passing the equality check, $d\le n$ by the dimension fields in the header. Each letter number is less than $|\Lambda|$ and each position is less than $d$. An accepting witness therefore needs at most
\[
 2\big(2n|\Lambda|+n\big)+1+2n^2+n
\]
bits. The lists can be decoded in polynomial time by scans and finite lookups. A decoder may use a default letter for an unrecognized number, since every pair of lists is subject to the same checks. Printing the train, comparing strings, checking the permutation and marking prefixes also take polynomial time. The finite-state test runs $d+2$ times. Thus the restricted language is in NP and, by Section~\ref{sec:machine}, NP-complete.
\end{proof}

\section{Testing, reconstruction and search on bit strings}\label{sec:general}
We now prove the polynomial-time assertions of Theorem~\ref{thm:gap} on deterministic multitape Turing machines. First we test a given order and write the output cores for any fixed $b\ge1$. We select rows by comparing ranks of successive prefixes and recompute samples as needed. Section~\ref{sec:local} gives an independent NP certificate and can be skipped for the search.

The search through width three uses these tests and partial ranks. Width four also requires computing the rules of Section~\ref{sec:count} from the input, including the block spaces and auxiliary trains. The machine revisits targets and tries extra words. Section~\ref{sec:finish} shows how the bound on distinct targets controls the lengths of the lists used in these repeated passes.

Use the fields and codes of Theorem~\ref{thm:gap}. Parse the input as in Corollary~\ref{cor:bits} and write $N$ for its bit length. Internally use unary lengths and indices. Frame every list item and the first member of each pair with the delimiter $D$ of Section~\ref{sec:machine}. A finite-field element uses its number in a fixed enumeration. A rational is a pair consisting of a signed binary numerator and a positive binary denominator in lowest terms. This pair takes no more bits than the rational input code.

\subsection{Finding a minor without expanding the cut matrix}\label{sec:minor}
\begin{proposition}[Complete cuts and point values]\label{prop:machine-cut}
Fix $j\ge1$. Given the decoded cores, $N$ in unary and a list of axis positions specifying a cut $S$, one can test $r(S)\ge j$ in polynomial time. If the test succeeds, one can return the physical indices of a nonsingular $j$-by-$j$ submatrix in polynomial time. Given a coordinate tuple one can also compute its tensor entry in polynomial time.
\end{proposition}

\begin{proof}
\begin{samepage}
Fix a set $S$ of axes. For zero-based coordinate indices write $[m]_0=\{0,\ldots,m-1\}$. At bond $t$ a row $v$ has coordinates $(\sigma,y)$, where $\sigma$ permutes $[j]_0$ and $y\in[w_t]_0^j$. At axis $t$ choose $z\in[n_t]_0^j$. For $x\in[w_{t-1}]_0^j$ the output at bond $t-1$ is given by
\[
 (M_{t,z}v)(\sigma,x)=
 \sum_{y\in[w_t]_0^j}\left(\prod_{a\in[j]_0}
 G_t[z_{\tau(a)}]_{x_a,y_a}\right)v(\sigma,y),
 \qquad
 \tau=\begin{cases}\sigma & t\in S,\\ \mathrm{id} & t\notin S.\end{cases}
\]
\end{samepage}
Start at bond $d$ with the all-ones row. Call the rows obtained at bond $t$ by all choices at axes $d,\ldots,t+1$ reachable. At bond zero use the linear functional
\[
 \lambda(v)=\sum_\sigma \operatorname{sgn}(\sigma)\,v(\sigma,0^j).
\]
For a fixed sequence of choices, block $\sigma$ computes a product of $j$ tensor entries, matching column $a$ with row $\sigma(a)$. Thus the readouts of the reachable rows are the determinants of all $j$-by-$j$ submatrices at $S$, with repetitions allowed.

\paragraph{Which rows to keep.}
Start with the singleton list at bond $d$. At axis $t$, apply all $M_{t,z}$ to all saved rows. In this candidate list retain row $i$ exactly when the rank of the first $i$ rows exceeds that of the first $i-1$, numbering rows here from one. At each prefix the retained rows span the prefix. Indeed, a discarded row is already in the span of its predecessors. At most $j!w_{t-1}^j$ rows survive. By linearity they span all reachable rows at bond $t-1$ and are themselves reachable. Thus $r(S)\ge j$ precisely when some final retained row has nonzero readout.

To recover the indices, store with each row the list of tuples chosen so far. Prepend $z$ when extending the row. Keep the same indices in the list of pairs as in the list of rows alone. The first nonzero readout now gives a tuple at every axis, in supplied order. On $S$ these tuples specify the rows of the minor, and on $S\compl$ they specify its columns.

\paragraph{Rank comparisons.}
For an explicit list with a unary column count we use that many entries per row, padding with zeros if needed. Over a fixed finite field, perform the pivot scan of Section~\ref{sec:work}. Each nonzero pivot lowers the dimension of the current row span by one, since the kernel of the update on that span is the line through the pivot row. At the end all rows are zero. Using fixed-length field words within this scan keeps every row length constant, and the pivot count is at most the column count.

Over $\mathbb Q$ we use polynomial-time rational matrix rank \cite{schlesinger}. The routine clears denominators row by row and uses fraction-free Bareiss--Jordan elimination. The integer entries at successive stages are controlled by minors of the cleared matrix. For entries of magnitude at most $B$ a minor of size $k$ has magnitude at most $k!B^k$, so these numbers have polynomial bit length. Computing all prefix ranks thus takes polynomial time in the explicit table size and unary column count.

\paragraph{Controlling the list sizes.}
Put $u=j!N^j$. On a valid input the retained list has at most $u$ rows of length at most $u$. A rational coordinate of a reachable row is a product of $j$ suffix contractions. By \eqref{eq:point}, clearing by the $j$th power of the suffix denominator product gives magnitude at most $2^{2Nj}$ with denominator at most $2^{Nj}$. Hence $6Nj+11$ bits suffice. For later use allow the larger bound
\[
 m=\max\{6Nj+11,\ 4(u^2+2Nju)+11\}
\]
over $\mathbb Q$. Over a finite field take $m=|K|$.

\begin{samepage}
A list of at most $k$ words of length at most $h$ uses at most $\mathrm{fr}(k,h)=k(2h+1)$ bits. The rows alone take at most $\mathrm{fr}(u,\mathrm{fr}(u,m))$. Each labelled item pairs a row with at most $N$ tuples of $j$ unary positions bounded by $N$. Thus the list of pairs takes at most
\[
 \mathrm{fr}\big(u,2\mathrm{fr}(u,m)+1+\mathrm{fr}(N,\mathrm{fr}(j,N))\big)
\]
bits. After each selection replace a list exceeding its bound by the empty list. This never changes a valid computation and bounds the stored lists even on arbitrary core records with an incorrect length parameter.
\end{samepage}

\paragraph{Time per layer.}
For fixed $j$, all tuples and permutations in one step can be listed in polynomial time in the unary dimensions. Each new coordinate is a sum of products with $j+1$ factors. Binary rational multiplication and addition over a list take polynomial time. For a sum, use the product of the denominators as a common denominator. Its bit length is at most the sum of their bit lengths. Adding the scaled numerators requires at most logarithmically many extra bits in the number of terms. Reduction uses the Euclidean algorithm. Finite-field arithmetic uses fixed tables.

Consequently, from a bounded saved list we can form the entire candidate table, select the rows and check the new length in polynomial time. The bound on the saved list is independent of the number of steps already taken. Iterating over the supplied cores and computing the final readouts therefore takes polynomial time.

For a point evaluation, use the suffix vectors of Section~\ref{sec:encoding} with the same length check. A completed vector has at most $N$ entries, each using at most $6N+11$ bits over $\mathbb Q$ or $|K|$ bits over a finite field. Thus the corresponding list bound again preserves every valid step, and the computation has polynomial running time.
\end{proof}

\subsection{From a permutation to the output bits}\label{sec:emit}
For every fixed $b\ge1$ we test a pair consisting of an arbitrary bit string and a list of positions. The output on success is $1y$ for the train code $y$. For $1\le b\le4$ the search takes only the bit string and on success returns $1D(p)y$, where $p$ is the framed unary list code of the order. Both procedures return the empty word on failure, including malformed train inputs.

\begin{proof}[Testing a given order, reconstruction and width one]\label{pr:lower}
Given a train string and a list of positions, require a valid parse, list length $d$ and the presence of every position from zero to $d-1$. Position $t-1$ denotes axis $t$ for $1\le t\le d$. Apply Proposition~\ref{prop:machine-cut} at $j=b+1$ to each prefix. Both endpoint ranks are at most one, so including the endpoints is harmless. Return failure if the input or permutation is invalid or any prefix test finds a minor. This decides success in polynomial time.

The permutation alone certifies membership in the general language. Each position $i$ occurs once and its framed unary code has length $2i+1$. The total is
\[
 \sum_{i=0}^{d-1}(2i+1)=d^2\le N^2.
\]
Thus the general language is in NP for the fields and codes of Theorem~\ref{thm:gap}. For $b\ge5$, NP-hardness from Theorem~\ref{thm:restricted} gives the NP-completeness assertion of Theorem~\ref{thm:gap}.

\paragraph{Computing cores from adjacent cuts.}
On success we use Proposition~\ref{prop:machine-cut} to search a cut $S$ at sizes $b,b-1,\ldots,1$. At the first size detected, run the labelled sweep at that size. This returns a nonsingular submatrix of size $\min(b,r(S))$, specified by its row and column tuples. If all tests fail, return size zero. Applied to the empty cut, this detects $T=0$, in which case we print zero cores with all bonds one.

Otherwise, to compute the core for axis $i$ in the new order, let $J$ be the preceding prefix. Find the minors for $J$ and $J+i$ independently. At the start use the unique empty row index, and at the end the unique empty column index. Each internal cut gives a full-rank minor. When searching $J+i$ we append $i$ to the prefix list for $J$. The next core recomputes the search on that very list. Determinism thus gives both cores the same tuples in the same order.

Consider the slice for physical index $x$ at axis $i$, and let $u$ be a selected row tuple on $J$. The selected column tuples $\gamma_a$ at $J+i$ give the right-hand side $\eta$ of the system in Section~\ref{sec:recovery}. For an internal cut, the selected row tuples $\rho_s$ there give the coefficient matrix. Explicitly,
\[
 \eta_a=T(u,x,\gamma_a),\qquad (A^\top)_{as}=T(\rho_s,\gamma_a),
\]
where the arguments are placed in \emph{supplied} order before each call to Proposition~\ref{prop:machine-cut}. For the last core use $\eta_0$ directly. Otherwise, for entry $k$ of the new row take coordinate $k$ of the Cramer solution to $A^\top c=\eta$. These are precisely the expansions proved correct in Proposition~\ref{prop:short}. Thus the cores together realize $T$ and attain the minimum positive bond dimensions, also when $d=1$.

\paragraph{Time and decoding.}
The machine recomputes $A^\top$, $\eta$ and the solution for each output entry. The arithmetic count in Section~\ref{sec:recovery} applies to the version that stores samples. Here there are only $b$ possible positive system sizes. For each, the permutations in the determinant formula form a fixed list. All samples have polynomial bit length, and the required products, sums and divisions take polynomial time. The denominator is nonzero by the choice of the minor.

The output has at most $b^2\sum_i n_i\le b^2N$ entries. Loop through the cores in the proposed order, and within each core through physical indices, rows and columns, with columns varying fastest. Every entry uses polynomial time on data from the original input and the order, independently of all earlier output. Writing the header and encoding the entries as in Section~\ref{sec:encoding} therefore takes polynomial time as well.

By Corollary~\ref{cor:bits}, decoding the train code $y$ preserves the bonds. Its axis in position $t$ has dimension $n_{\pi(t)}$, and the decoded tensor $T'$ satisfies
\[
 T'(x_{\pi(1)},\ldots,x_{\pi(d)})=T(x_1,\ldots,x_d).
\]

\paragraph{When the order is not supplied.}
Let a polynomial-time map on all bit strings return a list of positions that gives a successful order on every yes instance. Test the list and include its code in the output on success. No list can pass on a malformed string or a no instance. Thus we decide membership and produce both outputs in polynomial time.

At $b=1$ take the supplied order. Indeed, over any field, success of one order implies success of every order. Assume $T\ne0$. If $r(C)=1$, splitting off the factor on $C$ gives $r(P)=r(P\cap C)r(P\cap C\compl)$ by the Kronecker product formula. Hence intersecting with $C$ cannot increase rank, and by complements neither can taking the union with $C$. For any two consecutive prefixes $P,P+i$ of a successful order, intersect $P+i$ with $P\compl$ to get $r(\{i\})=1$. Taking unions of singletons shows that every cut has rank one. The zero tensor admits every order as well.
\end{proof}

\begin{samepage}
\subsection{An alternative certificate with local equations}\label{sec:local}
One can also verify success without computing any row basis. The idea is to supply a sequence of subspaces containing all reachable rows. This uses the closure argument familiar from weighted automata, where testing a final functional on a basis of the reachable space suffices to establish vanishing on all words \cite[Propositions~2.1 and 2.2]{kiefer}. Here the spaces change with the bonds, but a verifier can check the relations at each core independently.

\begin{lemma}[Certificates for one cut]\label{lem:certify}
Use $M_{t,z}$ and $\lambda$ from the proof of Proposition~\ref{prop:machine-cut} with $j=b+1$. Over any field, $r(S)\le b$ if and only if there are lists of rows $(v_{t,i})_{i\in[r_t]_0}$ at the bonds with $0\le r_t\le j!w_t^j$ satisfying the following conditions. The last list consists of the all-ones row alone. The functional $\lambda$ vanishes on every row of the first list. At each axis $t$, for each $z\in[n_t]_0^j$ and $a\in[r_t]_0$, there are scalars $c_{t,z,a,i}$ such that
\begin{equation}\label{eq:local}
 M_{t,z}v_{t,a}=\sum_{i\in[r_{t-1}]_0}c_{t,z,a,i}v_{t-1,i}.
\end{equation}
\end{lemma}
\end{samepage}
\begin{proof}
The equations use the same coefficients at every coordinate $(\sigma,x)$. Hence each map takes the span on the right of the core into the span on the left. Induction from bond $d$ shows that every reachable row belongs to the corresponding span. At bond zero $\lambda$ therefore vanishes on every reachable row, giving $r(S)\le b$. This argument permits dependent rows and even rows that are never reached.

Conversely, at each bond choose a basis from the reachable rows. The ambient dimension bounds its size. Extending a suffix by one more label tuple produces a reachable row at the preceding bond, so it has the required coordinates in that basis. The right boundary gives the prescribed singleton and the rank bound gives vanishing at the left boundary.
\end{proof}

\paragraph{Encoding and checking the equations.}
For each of the $d+1$ prefixes supply $d+1$ bond records. Each gives a unary row count and a table of entries keyed by $(i,\sigma,x)$. At the left of core $t$ also give the coefficients in \eqref{eq:local} keyed by $(z,a,i)$. The first matching entry is used and a missing key means zero. Check all counts, the boundary conditions and every coordinate of every equation. Lemma~\ref{lem:certify} proves soundness without any requirement on the order or uniqueness of keys.

The witness also gives the permutation and the core records, including both bonds at each core. Check the permutation, positivity, matching dimensions, unit exterior bonds and the entry counts. Require a nonempty core list whose encoding is exactly the input bit string. These checks hold the verifier to the supplied tensor even for malformed inputs. For a core of $h$ input coefficient bits each dimension and the entry count are at most $h$. Each internal scalar word uses at most $k$ times its input length, where $k=1$ over $\mathbb Q$ and $k=|K|$ over a finite field. Thus the entry list takes at most $(2k+1)h$ bits. Including three framed unary dimensions and framing the whole record gives at most $(21+4k)h$ bits.

For the reachable bases in the lemma, at most $u^2$ entries and $N^j u^2$ coefficients per bond suffice, with $u=j!N^j$. The left side of \eqref{eq:local} is itself reachable at bond $t-1$. Over $\mathbb Q$ choose independent columns of the basis matrix there. Clear the same suffix denominator power on both sides. Cramer's rule bounds the absolute numerators and denominators by $2^{u^2+2Nju}$, so the bound $m$ in the proof of Proposition~\ref{prop:machine-cut} covers the coefficients too. Thus a polynomial-length witness exists. The checks use scans, unary ranges and sums of products as above. They take polynomial time in the combined input and witness length, since each equation uses only the supplied records.

\subsection{Finding an order at widths two and three}\label{sec:small-time}
The search uses ordinary cuts for the paths and general partial ranks to find the components. A component is specified by a list of its axes in the supplied order. At widths two and three we can work on the \emph{whole} train without writing a separate train for the factor.

\begin{proposition}[Partial ranks and components]\label{prop:partial}
For a valid input and disjoint sets of axes $L,R$ given by lists of positions, one can compute $\min(5,h(L,R))$ in polynomial time. For any threshold $1\le j\le5$ attained, one can also return the labels of a witnessing minor from Lemma~\ref{lem:oracle} in polynomial time. For a nonzero tensor one can list the components of Lemma~\ref{lem:components} in polynomial time, each exactly once.
\end{proposition}
\begin{proof}
For threshold $j\in\{1,\ldots,5\}$ use the grid $\Sigma=\{0,\ldots,j\}$ over $\mathbb Q$. For a fixed finite field $K$, choose an extension $F$ of cardinality $|K|^3$ and a grid of six distinct elements of $F$, both fixed before reading the input. Apply the inclusion to the core entries by table lookup. We can use $F(t)$ as the infinite extension in Section~\ref{sec:oracle}. By the grid argument, testing at the six elements in $F$ gives the same answer for threshold $j$ as over any further extension.

Run the unlabelled sweep of Proposition~\ref{prop:machine-cut} with the menus of Lemma~\ref{lem:oracle}. On an axis of dimension $n$ enumerate $j$ positions and $j$ weights, each weight a grid value or blank. On $L$ and $R$ ignore the weights and use the positions as row and column choices respectively. Elsewhere add the weighted coordinate covectors, treating a blank as zero and using the same sum throughout the minor. This covers every allowed choice, since a blank can use any position. Including repetitions the list has $n^j(|\Sigma|+1)^j$ entries, since even a blank carries a position. Forgetting these positions gives the same choices as the smaller menu counted in Lemma~\ref{lem:oracle}, and repetitions do not change the span. Each factor in the transition uses a weighted sum of slices.

For fixed $j$ one can enumerate all position and weight tuples in polynomial time. Selection by prefix ranks again keeps actual rows that span all reachable rows, so vanishing of every final readout means $h(L,R)<j$. Use the length check of Proposition~\ref{prop:machine-cut} for rows alone, with $m=|F|$ over the finite extension. Over $\mathbb Q$ take $m=2H+2Nj+11$ with $H=j(2N+2jN)$ as in Section~\ref{sec:work}. Indeed the denominator divides the $j$th power of the suffix denominator product and the cleared coordinate has magnitude at most $2^H$. Thus the same time argument applies. Return the first threshold met in descending order, or zero if none is met.

To recover a pivot, retain the suffix of position and weight tuples with each row, comparing ranks on the row coordinates alone. Each label has at most $N$ tuples. A tuple uses $j$ unary positions bounded by $N$ and weights from a fixed finite alphabet. Including this extra list in the length check still gives a polynomial bound. The label of any row with nonzero final readout now specifies both the coordinate indices and the common outside evaluation. All entries of the pivot lie in the grid field, even when the rank hypothesis is over an infinite extension.

The test $h(\varnothing,\varnothing)<1$ detects the zero tensor. Otherwise, for each $i$, list $i$ and every $k\ne i$ with $h(\{i\},\{k\})\ge2$ in increasing order. This gives the entire component containing $i$, since each component is a clique. Retain the list only at its least member. These scans take polynomial time.
\end{proof}

\paragraph{Compiling a high interval.}
In Proposition~\ref{prop:high} let $g$ list \emph{all} axes of the train in supplied order, including the boundaries. To read a shifted rank, add $4-b$ to the capped ordinary rank and cap again at five. Require $J\subseteq G$ and shifted rank at most four at $J$, even if $J=G$.

Store the path so far and the current cut $P$, the latter in the order of $g$. Among axes in $G\setminus P$, try moves giving shifted rank three in the order of $g$, followed by those giving rank four in reverse order. For each possible first step compute a trial of at most $|g|-1$ further steps. Keep the first successful trial.

Use $|g|$ phases. Within a trial, reaching the target, reaching rank three or finding no move leaves the state unchanged for the remaining steps. A trial succeeds exactly if it ends at the target or at rank three. A phase at the target or with no successful trial leaves its input unchanged. Thus at the end we return a word only if we reached the target. These bounded loops may recompute ranks used in the query count of Proposition~\ref{prop:high}.

Let $B$ be the bit length of $g$. Appending a name from $g$ and storing a cut obtained by filtering $g$ increases the encoded state length by at most $3B$, including the framing of the path. A trial, starting with a singleton path and a filtered cut, uses at most $1+3B|g|$ bits for this pair when $|g|>0$. The outer state grows by at most this amount per phase. These estimates also bound the loops on arbitrary input lists. Each scan uses polynomial time by Proposition~\ref{prop:partial}, so the entire interval takes polynomial time.

\begin{proof}[Widths two and three in Theorem~\ref{thm:gap}]
Use the supplied order for the zero tensor. Otherwise run Corollary~\ref{cor:low}. Width two uses one interval. At width three list the components by Proposition~\ref{prop:partial}. For each nonsingleton try the ordered endpoint pairs and take the first successful word, with its endpoints restored. There are at most $d^2$ pairs in all. Use an empty list when no word is found. Concatenate in component order. On yes instances this gives a successful order, and the procedure runs in polynomial time on all strings. Section~\ref{sec:emit} supplies the final test and both outputs.
\end{proof}

\paragraph{Changing the target.}
For any fixed positive target $a$, a polynomial-time procedure that returns a successful order on each solvable component of a nonzero tensor suffices for the whole search. Each call takes the full input string and one component list. As above, use the supplied order on zero and concatenate the component orders otherwise. Lemma~\ref{lem:components} gives correctness on yes instances and Section~\ref{sec:emit} gives the decision and output guarantee.

To pass from $a$ to any $1\le b\le a$, pad by $t=a-b$ as in Lemma~\ref{lem:pad}. In fact, the padding map runs in polynomial time even when $t$ is supplied in unary. Leave invalid strings unchanged. On valid inputs print the enlarged cores by copying entries or inserting zeros and ones. Every dimension is at most $N+t$, and the two boundary bonds stay one even for a single core. For every list of positions, success at $b$ on the original input is equivalent to success at $b+t$ on its image. Thus for fixed $t$ this is also a polynomial-time many-one reduction of the decision languages. Use the components of the padded train for the search and the original train for reconstruction.

\paragraph{Encoding one component.}
At width four it is convenient to give the search an actual train on a single component $C$. Find a tuple $a$ with $T(a)\ne0$ by recovering a size-one minor at the empty cut using Proposition~\ref{prop:machine-cut}. Freeze the axes outside $C$ at $a$ and renumber the retained axes consecutively in supplied order. By Lemma~\ref{lem:components}, the resulting tensor is a nonzero scalar multiple of the component factor. It is connected and its successful orders correspond under renaming to successful orders of $C$.

To write this train, process the cores from right to left. Until reaching the first retained axis, keep a column, initially $1$, multiplying it on the left by each frozen slice. At the first retained axis multiply every slice by this column. Thereafter a frozen slice multiplies every slice of the first saved core on the left, and a retained core is prepended unchanged. This preserves the contraction of the processed suffix at every step.

The new dimensions are at most $N$. Each computed entry is a sum over paths through a consecutive group of cores. Over $\mathbb Q$, clearing by the product of their denominators gives integer magnitude at most $2^{2N}$ by the estimate for point evaluation. Take $m=6N+11$ bits per entry, or $m=|K|$ for the internal finite-field code. The three framed unary dimensions and entry list of a new core take at most $6N+3+N^3(2m+1)$ bits. Enforce this bound after each update, as in Proposition~\ref{prop:machine-cut}. Each step adds at most one core and uses only polynomially many dot products of polynomial bit cost. Re-encoding in the original coefficient code therefore takes polynomial time.

\subsection{Selecting blocks at width four}\label{sec:aux-time}
Consider a nonzero connected train, now writing $N$ for its bit length and $d$ for its number of axes. Do arithmetic over the grid field $F$, which is $\mathbb Q$ for rational inputs and the fixed finite extension of Proposition~\ref{prop:partial} otherwise. Interpret the structural results over the infinite field $\mathbb Q$ or $F(t)$, respectively. We will need no rational-function arithmetic.

\paragraph{Intervals and witnesses.}
Store sets in the supplied axis order. To compute reachability from an axis, start with that axis and add all out-neighbors of the current set in each of $d$ rounds. Every reachable axis is then present, since repetitions on a path can be removed. Thus finding the intervals as in Section~\ref{sec:count} takes polynomial time, using Proposition~\ref{prop:partial} for the queries. The same holds for the rank tests and witness growth at a target $S$, taking the first improvement in each round. For each selected axis not forced left, keep its block if every selected axis reaching it is reachable from it. Mutual reachability identifies the block. Removing duplicates leaves exactly the selected maximal blocks of Section~\ref{sec:paths}.

\paragraph{Computing all block spaces from one pivot.}
Suppose at least $177$ blocks remain. Use $C,D,k$ from \eqref{eq:cube}, and find the labels of a size-$k$ pivot $P$ between $C$ and $D$ by Proposition~\ref{prop:partial}. For a block $K_i$ we need the span of the matrices $F_i(x)$ as its coordinate tuple $x$ varies. Listing these tuples would be too expensive.

Sweep from right to left, carrying $k^2$ bond vectors together, one for each position in the pivot. At $C$ and $D$ use the coordinate chosen by its pivot row or column. On $K_i$ try every physical index at the current axis, using the same index for all $k^2$ vectors. Elsewhere use the common outside evaluation. Keep an independent spanning subset after each axis. At a bond of dimension $p$ this retains at most $k^2p$ rows. By linearity the final rows span all $F_i(x)P$, so multiplying each by $P^{-1}$ on the right gives a spanning list for $V_i$ of length at most $k^2$. With no varying block the same sweep returns $P$ itself.

Each retained coordinate is an actual suffix contraction. Over $\mathbb Q$ the weights have magnitude at most $2^{2k}$. Clearing by the suffix denominator product bounds the integer magnitude by $2^{2N+2kN}$, as in Section~\ref{sec:work}. Thus the row length checks and rank comparisons again take polynomial time. Normalization uses only systems of size $k\le4$.

\paragraph{Selecting the family.}
Test internal commutation on the spanning lists. Among the retained indices use four slots, each blank or holding an index, to try the generating sets of Lemma~\ref{lem:extract}. For each set start with the identity. In each round adjoin the left products of the generators with the current basis and take a basis of the resulting span. A stable span is the generated algebra, so $k^2+1$ rounds suffice. Compare ranks to test containment of each $V_i$. Take the first qualifying algebra of minimum dimension $s$ and the first $N_s$ retained indices that it covers.

There are at most $(d+1)^4$ tuples. The matrix size and number of product rounds are bounded by constants. The computations therefore take polynomial time. Invertibility of the pivot, ranks, containment and commutation are unchanged by scalar extension. Hence the computed basis over $F$ remains a basis of the chosen algebra over the infinite field.

\paragraph{Characters from a spanning list.}
One step in Section~\ref{sec:count} concerns the action $E\oplus K_\chi$. We first consider the algebra as a separate input, over the field in which the characters are sought.

\begin{samepage}
\begin{proposition}[Computing characters]\label{prop:chars}
Fix the matrix size $m$ and let $K$ be $\mathbb Q$ or a fixed finite field. Given a list spanning a two-dimensional subalgebra $\A\subseteq M_m(K)$ containing $I_m$, one can list its $K$-valued characters without repetition and evaluate each on any element of $\A$. The list has length at most two. Both operations take polynomial time.
\end{proposition}
\end{samepage}
\begin{proof}
Choose a matrix $Z$ from the list and indices $i,r,c$ with
\[
 \ell(Z)\ne0,\qquad \ell(Y)=Y_{rc}-I_{rc}Y_{ii}.
\]
If the search failed all listed matrices would be scalar. Thus $I,Z$ form a basis. For $Y=uI+vZ$ read $v=\ell(Y)/\ell(Z)$ and $u=Y_{ii}-vZ_{ii}$. Write $Z^2=\alpha I+\beta Z$ this way. A character sends $Z$ to a root $z\in K$ of $z^2=\alpha+\beta z$. Conversely $Y\mapsto u+vz$ is unital and multiplicative for each such root, as one sees by checking products of the two basis elements. Store $Z$, the three indices and $z$ for each distinct root. There are at most two.

Over a fixed finite field try all elements. This works also in characteristic two. Over $\mathbb Q$ write $\beta^2+4\alpha=p/q$ in lowest terms with $q>0$. Form
\[
 s=\frac{\lfloor\sqrt{\max(p,0)}\rfloor}{\lfloor\sqrt{q}\rfloor},
 \qquad z_\pm=(\beta\pm s)/2.
\]
Discard repetitions and test the original equation. If a rational root $z$ exists, the discriminant is $(2z-\beta)^2$, so both integer square roots are exact and one candidate is $z$. Scanning the list takes a bounded number of field operations per matrix. Binary integer square roots and the arithmetic on these entries take polynomial time.
\end{proof}

Apply Proposition~\ref{prop:chars} with $K=F$ and store the values of each character on the computed basis. In the finite-field case this gives all characters after extension to $F(t)$. Indeed, any new root of $z^2=\alpha+\beta z$ would be a nonconstant rational function algebraic over $F$, whereas every nonconstant rational function in $t$ is transcendental over $F$. Thus we can use the same list of character values for all blocks.

\paragraph{Computing the endpoint matrices.}
When $s\ge4$ the target is unreachable by Theorem~\ref{thm:repair}. For $s=2,3$ let $A_1,\ldots,A_s$ be the computed basis. We need the linear extension $L$ used in Section~\ref{sec:count}. Choose $s$ matrix positions for which the restricted columns $A_v$ give a nonsingular $s\times s$ matrix. Such positions exist by independence and we can try them all. For a matrix $Y$, let $c(Y)$ be the inverse matrix times the column of entries of $Y$ at those positions. On the algebra this gives the coordinates of $Y$.

For a $k\times k$ matrix $X$ form the $s\times s$ matrix with columns
\[
 c(XP^{-1}A_v),\qquad 1\le v\le s.
\]
For $s=3$ this is $L(X)$. For $s=2$ and a character $\chi$, adjoin a scalar diagonal block $\sum_{i=1}^2 c_i(XP^{-1})\chi(A_i)$ to obtain $L(X)$. At $X=aP$ these formulas give left multiplication by $a$ and, in the second case, the extra scalar $\chi(a)$. Changing basis acts by invertible changes on the two matrix indices, preserving the ranks of the internal cuts.

Evaluate these maps at the matrix units and form the auxiliary train of Section~\ref{sec:count} over $F$. Inversions have bounded size, and each contraction entry is a dot product with polynomially many terms of polynomial bit length. The entry count there gives a polynomial bound on the encoded train. Use its own length for the checks in the cut sweeps. To cap a cut rank at five, test the upper bounds $0,1,\ldots,4$ and take the first that holds, or five if none holds. With $\ell$ already on the left and $r'$ on the right, run the high interval algorithm at width four from $\{\ell\}$ to $\{\ell\}\cup B$. The returned word on success lists exactly $B$. Each such test takes polynomial time.

\subsection{Completing the search at width four}\label{sec:finish}
The machine tries more candidates than the tables of Section~\ref{sec:count} and may revisit the same target. For the time bound we need only the bound on the \emph{number of targets} in Theorem~\ref{thm:main}.

\paragraph{Which block to delete.}
Use the same slots for each block of the family. For $s=3$ put the result of the regular auxiliary test in both slots. For $s=2$ read the saved interval result for the regular slot and run the auxiliary test for each character in turn. A slot contains either no word or one word. Mark the slots containing a word. Assuming correct answers on the smaller intervals, the marks give exactly the successful types by Section~\ref{sec:count}. For the regular slot the saved orientation may be reversed, and for the dual slot reversal gives a dual order. Choose the first block $Z$ maximizing the number of blocks whose marked slots are contained in those of $Z$. This is the choice in Theorem~\ref{thm:repair}.

For each block $B$ collect the empty word, every word in its slots and all their reversals. Given a shorter word $w$, try each block $B$ and each gap of $w$. Remove $B$ from both parts of $w$, and at the gap insert any word from the collection for $B$ followed by any word from the collection for $Z$. The choices can come from different slots. Each collection contains an appropriate internal order for every successful type, so the required repair occurs. The full path test discards any invalid combination.

Theorem~\ref{thm:repair} pairs slots of a common type and needs at most $72$ trials per gap. Given correct answers on the smaller intervals, we can also bound the machine list including repetitions and pairs of different types. For $s=2$ there are at most three slots per block, giving at most seven words including reversals and the empty word. For $s=3$ two slots give at most five words. Thus the number of candidates generated from a single word $w$ is at most
\[
 \begin{cases}
 15\cdot7^2(|w|+1)=735(|w|+1) & (s=2),\\
 36\cdot5^2(|w|+1)=900(|w|+1) & (s=3).
 \end{cases}
\]

\paragraph{One interval.}
Use the four rules of Section~\ref{sec:count}, with these trials for the deletion rule. For boundaries $J,H$ and goal $G=H\compl$, form the lists $X_0,\ldots,X_{|G|}$ of that section, storing each target in supplied order and removing duplicates. Keep $X_{|G|}$ fixed for the following computation.

Start with an empty list of successful words. In each of $|G|+1$ rounds visit every target $S$ on the fixed list. Try the empty word and the trials for $S$ built from \emph{all} words saved in the previous round. In particular, a word need not have come from a child. Keep the first word that lists $S\setminus J$ exactly once and passes every cut test from $J$, if there is one. The new list consists of these successful words.

After $t$ rounds the list contains a path to every reachable $S\in X_{|G|}$ with $|S|<t$. At $J$ the empty word suffices. Otherwise $S$ has a reachable child of strictly smaller size, also in $X_{|G|}$ by closure. Induction supplies a word for that child in the previous round, and any such word suffices by the local rules. Every saved word passed the path test at its own target. After the last round apply the test at $G$ to the saved words and return the first success, or report failure.

\begingroup
\widowpenalty=10000
\paragraph{All intervals.}
List the usable interiors and their boundaries as in Section~\ref{sec:aux-time}. Start with no saved answers. In each of $d$ passes solve every listed interval, reading only the previous pass for its regular slots. Save one answer per interval for the next pass. After $t$ passes all listed interiors of size less than $t$ have correct answers, including failures. This follows by induction since each request concerns a strictly smaller interior, by Section~\ref{sec:count}. The induction requires no agreement between the particular words found on successive passes. All listed interiors are proper, so after $d$ passes we can solve the full interval once.\par
\endgroup

\begin{samepage}
\paragraph{Bounding the lists.}
A pass may process a large interval before all its dependencies are ready. We therefore bound the intermediate lists even when the answers used are arbitrary. Using the list bound $\mathrm{fr}$ of Section~\ref{sec:minor}, replace a target list, a list of saved words or a saved interval answer by the empty list if its encoding exceeds
\[
 \mathrm{fr}\big(\tabbound_{182}(N),\mathrm{fr}(N,N)\big)
\]
bits. For an interval whose smaller dependencies are correct, each list of targets has at most $\tabbound_{182}(N)$ members by Section~\ref{sec:count}. There is at most one saved word per target. Every target and every successful word has at most $N$ names with unary length at most $N$. The length checks therefore preserve every computation needed for the two inductions.
\end{samepage}

\begin{samepage}
On bounded lists, generating and checking all trials takes polynomial time by Sections~\ref{sec:small-time} and~\ref{sec:aux-time}. With at most $\max(0,4d-6)$ catalogue entries and polynomially many rounds per interval, the full search takes polynomial time.

\begin{proof}[Width four in Theorem~\ref{thm:gap}]
For a valid nonzero train, list the components and encode each factor by Section~\ref{sec:small-time}. Run the full interval search on each, translate the answers back to the original axis names and concatenate. A failure on any component precludes a successful order by Lemma~\ref{lem:components}. Otherwise the concatenation is successful. On a zero train use the supplied order. The final test and reconstruction of Section~\ref{sec:emit} give the required machine, including rejection of malformed inputs. This completes the proof of Theorem~\ref{thm:gap}.
\end{proof}
\end{samepage}

\section{The threshold}
Theorem~\ref{thm:gap} places the boundary between widths four and five over the rationals and fixed finite fields. With no bound on the input width, the polynomial-time algorithm through width four finds a successful order whenever one exists and writes a train with every bond minimal in that order. Theorem~\ref{thm:main} bounds the size of the search tables over any field.

For every fixed $b\ge5$, Theorem~\ref{thm:restricted} shows that deciding whether reordering can save one state on the specified deterministic trains is NP-complete over any field with a coefficient code and reader. At $b=5$ this means going from six to five states on binary axes.

\paragraph{Preprint status and assistance.}
The author used substantial AI assistance in preparing this preprint from research notes and computational checks. The Lean proofs are at \mbox{\url{https://github.com/ixixi/tt-order-dichotomy}}. The repository's \href{https://github.com/ixixi/tt-order-dichotomy/blob/main/README.md}{\texttt{README.md}} links the results to their formal statements and audits. This preprint is for independent review and makes no claim of human peer review or priority.

\end{document}